\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,xcolor,etoolbox}
\usepackage{tikz,placeins}
\usepackage[colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheoremstyle{plain}{\topsep}{0pt}{\itshape}{}{\bfseries}{.}{5pt plus1pt minus1pt}{}
\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheoremstyle{standalone}{\topsep}{6pt plus6pt}{\itshape}{}{\bfseries}{.}{5pt plus1pt minus1pt}{}
\theoremstyle{standalone}
\newtheorem{defn}[thm]{Definition}
\newtheorem{introthm}{Theorem}

\newcommand{\guard}[1]{\BeforeBeginEnvironment{#1}{\begin{samepage}\setlength{\partopsep}{0pt}}\AfterEndEnvironment{#1}{\end{samepage}\nopagebreak[4]}}
\forcsvlist{\guard}{thm,lem,prop,cor,defn}
\guard{introthm}
\makeatletter
\AtBeginEnvironment{proof}{\@beginparpenalty\@M\partopsep0pt}
\patchcmd{\proof}{\topsep6\p@\@plus6\p@}{\topsep3\p@\@plus1\p@\@minus1\p@}{}{}
\makeatother
\title{The magic of free spheres}
\author{Codex and Teo}
\hypersetup{pdftitle={The magic of free spheres},pdfauthor={Codex and Teo}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study integration, diffusion and vibration on the classical, half-liberated and free spheres. The latitude polynomials recover the free hyperspherical law and describe heat released at a pole outside its stationary support. On the free ball two invariant integrals admit Weingarten formulas. The divergence integral selects a radial completion on which we construct a closed energy, a completely positive Poisson extension and its boundary normal derivative. On the 2 quantum balls, degree 3 already gives nonpolynomial harmonic extensions; the free boundary spectrum has exponential multiplicities. We distinguish this radial theory from projected spherical heat and the boundary obstruction on the universal ball. Stereographic charts and mixed coordinate laws lead back to the sphere, whose wave frequencies we compare with the quantum sphere played by Connes.
\end{abstract}

\medskip
\noindent {\em Dedicated to Alain}
\medskip

\begingroup\color{magenta}\hypersetup{linkcolor=magenta}
\makeatletter\patchcmd{\l@section}{\addvspace{1.0em \@plus\p@}}{\addvspace{0pt}}{}{}\makeatother
\tableofcontents\endgroup
\section*{Introduction}\addcontentsline{toc}{section}{Introduction}
On an ordinary sphere the same spherical harmonics serve two purposes.
They describe how a temperature distribution relaxes to equilibrium and
which frequencies occur when the sphere vibrates. What becomes of this
connection when the coordinates cease to commute? Connes' reconstruction
theorem \cite{Recon} recovers a compact Riemannian manifold from suitable
spectral data. For our spheres we begin with the coordinate algebra and its invariant
integral. Together they let us separate a polynomial of a given degree
from all polynomials of lower degree.

We work with the classical, half-liberated and free real spheres of \cite{BG}. All 3 have self-adjoint
coordinates satisfying $\sum_i x_i^2=1$. Their additional relations
range from commutation, through half-commutation, to no further relations.
The corresponding orthogonal quantum groups provide invariant integrals
and Weingarten formulas. Section~\ref{three} recalls these constructions
and develops the harmonic decomposition. On the free sphere,
taking the common kernel of adjacent contractions gives both the degree spaces
$V_r^\circ$ and the orthogonal polynomials of a single coordinate.

To pass from harmonics to heat we must choose a Laplacian. We use the
intrinsic spherical semigroup of \cite{DFW}. In each degree $r$, let
$Q_r$ be the orthogonal polynomial of one coordinate, normalized by
$Q_r(1)=1$. Its slope at the pole, $\lambda_r=Q_r'(1)$, is the
eigenvalue of the positive Laplacian $L$ on the entire harmonic space
$V_r^\circ$. With this convention $\lambda_1=1$ and the heat operator
at time $s$ is $e^{-sL}$. The successive gaps have a particularly
simple form (Section~\ref{lap}).

\begin{introthm}
For $N>2$, let $\lambda_r$ be the eigenvalue of $L$ on $V_r^\circ$,
put $g_r=\lambda_{r+1}-\lambda_r$, and write $N=2\cosh(2u)$ with $u>0$.
We have $\lambda_0=0$, $g_0=1$, and
\[
\begin{array}{ll}
 g_r^{cl}=1+2r/(N-1),&r\ge1,\\[3pt]
 g^*_{2m-1}=g^*_{2m}=1+2m/(N-1),&m\ge1,\\[3pt]
 g^+_{2m-1}=g^+_{2m}=\tanh((2m+1)u)/\tanh u,&m\ge1.
\end{array}
\]
In particular, with $c_N=\coth u$ and
$l_N=\sum_{j\ge0}(g_j^+-c_N)$, we have
$\lambda_r^+=c_Nr+l_N+O_N(e^{-2ur})$. The classical and
half-liberated eigenvalues grow quadratically with the degree.
\end{introthm}

The central process on $O_N^+$ gives a different second eigenvalue
even after matching the first (Section~\ref{lap}). The polynomials $Q_r$
also determine the equilibrium law $\mu_N$ of the latitude $x_N$ under
the invariant trace $h$. In Section~\ref{law} their orthogonality
measure recovers the free hyperspherical law of \cite{BCZ}.

\begin{introthm}
For $N>2$, let $-1<q<0$ satisfy $q+q^{-1}=-N$ and put
$a=2/\sqrt{N+2}$. The monic orthogonal polynomials of
$W=\sqrt{N+2}\,x_N$ are the monic normalizations of the continuous $q$-ultraspherical
polynomials $C_r(w/2;-q\,|\,q)$.
The negative parameter is covered by Theorem~\ref{rog}.
The support of $\mu_N$ is $[-a,a]$, and $W$
converges in law to the standard semicircle as $N\to\infty$.
\end{introthm}

In equilibrium the latitude lies in $[-a,a]$, with $a<1$. On the first-row
algebra $A_u\subset C_u(O_N^+)$ we can still evaluate $x_N$ at the
ordinary north pole, where its value is $1$. Since spherical heat acts
on $A_u$, we can release heat at this pole and ask how the latitude
law enters its stationary interval.

\begin{introthm}
Write $N=2\cosh(2u)>2$, $c_N=\coth u$, $a=1/\cosh u$ and $s_*=u/c_N$.
For $0<s<s_*$ the latitude law of intrinsic heat started at the north
pole character on $A_u$ has exactly one atom, at
\[
 b(s)=\frac{\cosh(u-c_Ns)}{\cosh u}.
\]
The remaining measure has a continuous density relative to $\mu_N$.
The atom reaches $a$ with vanishing mass. At $s=s_*$ the law is
absolutely continuous, with density asymptotic to a positive constant
times $(a-y)^{-1}$ at the upper edge. This density belongs to
$L^1(\mu_N)$ but not to $L^2(\mu_N)$. For $s>s_*$ it is continuous.
\end{introthm}

Section~\ref{pde} computes the atom's mass for every exterior starting
latitude. For a source at the pole, $s_*-\frac12\log N\to0$ as $N$ grows,
so the atom reaches the edge on the intrinsic cutoff scale of \cite{FTW}.

We then pass from the sphere to the ball. Let $C(B^N_+)$ be the
universal algebra of $N$ self-adjoint coordinates with $\sum_i x_i^2\le1$.
Deleting one sphere coordinate leaves the defect
$d=1-\sum_i x_i^2$; adjoining a self-adjoint square root of $d$ recovers
the sphere. Section~\ref{ball} expresses this as
\[
 C(S^N_+)\simeq C(B^N_+)*_{C([0,1])}C([-1,1]),
\]
where the common interval coordinate is sent to $d$ and $t^2$,
respectively. Choosing the positive square root gives the upper
hemisphere. For integration on the ball there is a further choice.
Rotations fix the squared radius, so their invariance cannot specify its
distribution. Two classical descriptions of uniform ball volume suggest
different invariant integrals in the free case.

\begin{introthm}\label{introball}
There is a unique state $\tau_{rad}$ on $C(B^N_+)$ satisfying
\[
 (N+k)\tau_{rad}(p)=N h_N(p|_{S^{N-1}_+}) \qquad (\deg p=k)
\]
for every homogeneous polynomial $p$, where $h_N$ is the invariant
spherical trace. It is an invariant tracial state. Deleting two
coordinates of $S^{N+1}_+$ gives another invariant trace $\tau_{N,2}$.
Both have Weingarten formulas and give $x_1^2$ the integral $1/(N+2)$,
while
\[
 \tau_{rad}(x_1^4)=\frac{2}{(N+1)(N+4)},\qquad
 \tau_{N,2}(x_1^4)=\frac{2}{(N+2)(N+3)}
\]
for every $N\ge1$.
\end{introthm}

For the divergence integral $\tau_{rad}$ the radius $\rho$ becomes a
central variable, and at each positive radius the angular variables
generate the reduced spherical algebra $A$. Section~\ref{radial}
identifies the resulting ball algebra with
\[
 B=\{F\in C([0,1],A)\mid F(0)\in\mathbb C1\}
\]
and equips it with the polar-coordinate energy. Evaluation at $\rho=1$
is restriction to the boundary, so we can ask how to extend data from
$A$ harmonically to the ball. For the projected integral $\tau_{N,2}$
there is a different starting point, namely heat on the ambient sphere.

\begin{introthm}
For $N\ge2$, the radial energy
\[
 E(F)=N\int_0^1\left(\|F'\|_2^2+
       \frac{N-1}{\rho^2}\|L^{1/2}F\|_2^2\right)\rho^{N-1}\,d\rho
\]
is closed. The Poisson extension $H:A\to B$ is unital and completely
positive, and on finite harmonic expansions it is
\[
 Hf(\rho)=\sum_k\rho^{\alpha_k}f_k,\qquad
 \alpha_k=\sqrt{\frac{(N-2)^2}{4}+(N-1)\lambda_k}-\frac{N-2}{2}.
\]
It is the unique continuous harmonic extension. Its boundary normal
derivative $L_{\partial}$ acts by $\alpha_k$ in degree $k$.
For finite-energy boundary data $f$, every extension $F$ satisfies
\[
 E(F)=N\|L_{\partial}^{1/2}f\|_2^2+E(F-Hf).
\]
Thus $Hf$ is the unique extension of least energy.
\end{introthm}

Classically $\alpha_k=k$. On both quantum balls $2<\alpha_3<3$, so a
nonzero degree-3 harmonic has no polynomial Poisson extension.
Averages of spherical heat operators give complete positivity
\cite{Cip,KM,SSV}. On the free sphere with $N>2$, the boundary semigroup
$e^{-tL_{\partial}}$ is compact for $t>0$. Its trace diverges because
the angular multiplicities grow exponentially.

For projected heat the defect $d$ measures the squared length of the
deleted coordinates. Section~\ref{ballpde} computes its evolution and
tests coordinate-preserving Poisson extension on the universal disk.

\begin{introthm}
Let $N,j\ge1$ and $M=N+j$. Intrinsic heat on $S^{M-1}_+$ preserves
the polynomials in the first $N$ coordinates. On their norm closure in
the spherical trace representation it gives a Markov semigroup preserving
$\tau_{N,j}$. For $d=1-\sum_{i=1}^N x_i^2$ we have
\[
 T_s d=\frac jM+e^{-2Ms/(M-1)}\left(d-\frac jM\right)
\]
for every $s\ge0$. For the universal disk $B^2_+$ there is no unital
completely positive map $C(S^1_+)\to C(B^2_+)$ sending both boundary
coordinates to the corresponding disk coordinates.
\end{introthm}

The obstruction comes from a $3\times3$ matrix pair with nonzero
defect which splits off from each of its disk dilations.
Section~\ref{ballpde} relates it to the matrix boundary
\cite{EHKM,EP,FB} and compares the self-adjoint setting with
Poisson transforms on Fock space \cite{PopHol,Pop}.

Classically, dividing the equatorial coordinates by one minus the height
sends the punctured sphere onto Euclidean space. On the free sphere we
must decide on which side to divide. Section~\ref{stereo} characterizes
the image of right division by a relation on the chart coordinates
themselves.

\begin{introthm}
In a unital $C^*$-algebra, let $t,x_1,\ldots,x_N$ be self-adjoint with
$t^2+\sum_i x_i^2=1$ and $1-t$ invertible. The correspondence
$z_i=x_i(1-t)^{-1}$ is a bijection onto families satisfying
\[
 (1+R)z_i=z_i^*(1+R),\qquad R=\sum_i z_i^*z_i.
\]
Its inverse is
\[
 t=(R-1)(R+1)^{-1},\qquad x_i=2z_i(R+1)^{-1},
\]
with $1-t=2(1+R)^{-1}$.
\end{introthm}

Symmetric division keeps the new coordinates self-adjoint at the cost
of losing the height. Already on the free circle, different heights can
give the same symmetric coordinate. The right chart also poses an
integration question. Its squared radius is a function of the latitude
alone, while its direction involves the other coordinates.
Section~\ref{moments} evaluates the Fourier coefficients of the latitude
density by a single residue and recovers the finite moment formulas
of \cite{BCZ}. We then examine which mixed moments are needed for block
radii and for the joint law of latitude and direction.

Connes' performance of \emph{Au clair de la lune} on a quantum sphere
\cite{Concert} suggests a question we can ask of our three spheres.
Once their first notes have been tuned alike, how far into the scale must
we go to hear a difference? We take the scalar wave frequency
$\omega_r=\sqrt{\lambda_r}$ as the pitch of degree $r$. There are
$\dim V_r^\circ$ independent modes at that pitch.

For chords we compare ratios of frequencies. The major third and
perfect fifth in just intonation have ratios $5/4$ and $3/2$ to the
root. We measure the signed error of a ratio $x$ from its target $y$
by $1200\log_2(x/y)$ cents. An octave contains $1200$ cents and an
equal-tempered semitone contains $100$. An error of $3.837$ cents
amounts to a relative frequency error of about $0.22\%$.

\begin{introthm}
For $N\ge3$, pitch first distinguishes the classical sphere from each
of the half-liberated and free spheres in degree 3, and distinguishes
the latter pair in degree 4. Multiplicity distinguishes these pairs
in degrees two and three, respectively. On $S^2_+$ the degrees
$8,12,17$ give frequency ratios
\[
 1:1.24723335\ldots:1.50005245\ldots,
\]
with maximum error below $3.837$ cents from the major triad $1:5/4:3/2$.
For the quantum-integer pitches $[r]_p=(p^r-p^{-r})/(p-p^{-1})$, with
$p=2^{1/12}$, the infimum of this error over all triples of distinct
positive degrees is $13.68628\ldots$ cents.
\end{introthm}

The quantum-integer scale in this comparison is the angular Dirac scale
of \cite{DS}, with the parameter fixed in the theorem. Connes credits
the spin geometry of \cite{BL}, whose full operator contains an additional
term. Section~\ref{music} explains how the choice $p=2^{1/12}$ relates
to the intervals in his melody.

The growth of the spherical eigenvalues also tells us where to look for
chords in higher degrees. On the free sphere $\lambda_r$ grows linearly,
so for every positive integer $b$ we have
\[
 \frac{\omega_{b^2m}}{\omega_m}\to b
 \qquad(m\to\infty).
\]
Thus the degrees $16m,25m,36m$ approach the frequency ratios $4:5:6$.
On the classical and half-liberated spheres, degrees $4m,5m,6m$ have
the same limit because their eigenvalues grow quadratically.
On the quantum-integer scale it is a fixed shift of degree that
approaches a fixed equal-tempered interval.

Figure~\ref{portrait} gives two ways of picturing the free two-sphere.
On the left, a unit vector in the Pauli representation assigns an
expectation to each coordinate. As the vector varies, the three
expectations trace a sphere of radius $1/\sqrt3$
(Proposition~\ref{pauliportrait}). On the right, the three scales show the frequencies
of the scalar wave equation. Their first two pitches coincide.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[shift={(1.65,2.05)}]
 \shade[ball color=magenta!9] (0,0) circle (1.18);
 \draw[black!65,line width=.45pt] (0,0) circle (1.18);
 \draw[magenta!55,dashed,line width=.5pt]
   (1.18,0) arc[start angle=0,end angle=180,x radius=1.18,y radius=.40];
 \draw[magenta!75,line width=.65pt]
   (-1.18,0) arc[start angle=180,end angle=360,x radius=1.18,y radius=.40];
 \draw[black!25,line width=.4pt] (0,0) ellipse[x radius=.43,y radius=1.18];
 \draw[->,black!65] (0,0)--(-1.36,-.48) node[left] {$m_1$};
 \draw[->,black!65] (0,0)--(1.36,-.48) node[right] {$m_2$};
 \draw[->,black!65] (0,0)--(0,1.48) node[above] {$m_3$};
 \fill[magenta!75] (0,0) circle (1.4pt);
 \node[align=center] at (0,-1.70) {Pauli representation\\$\sum_i m_i^2=1/3$};
\end{scope}
\begin{scope}[shift={(5.0,.65)},x=1cm,y=1cm]
 \draw[->,black!65] (0,-.10)--(0,3.40) node[above] {$\omega_r$};
 \foreach \y in {1,2,3} {
   \draw[black!50] (-.06,\y)--(.06,\y);
   \node[left] at (-.10,\y) {$\y$};
 }
 \foreach \x/\title in {1.45/{$S^2$},3.75/{$S^2_*$},6.05/{$S^2_+$}} {
   \node at (\x,-.36) {\title};
 }
 \foreach \x in {1.45,3.75,6.05} {
   \draw[black!20] (\x,1)--(\x,3.18);
 }
 \foreach \x/\y/\r in {
   1.45/1/1,1.45/1.732051/2,1.45/2.449490/3,1.45/3.162278/4,
   3.75/1/1,3.75/1.732051/2,3.75/2.236068/3,3.75/2.828427/4,
   6.05/1/1,6.05/1.732051/2,6.05/2.236068/3,6.05/2.683282/4} {
   \draw[black!75,line width=.7pt] (\x-.38,\y)--(\x+.38,\y);
   \fill[magenta!75] (\x,\y) circle (1.6pt);
   \node[right,font=\scriptsize] at (\x+.40,\y) {$r=\r$};
 }
 \node[anchor=west,font=\scriptsize] at (.45,3.72) {First four pitches, with $\omega_1=1$};
\end{scope}
\end{tikzpicture}
\caption{A matrix portrait and a musical portrait. Left: pure-state
expectations in the Pauli representation of $S^2_+$. Right: the
intrinsic scalar-wave pitches for $N=3$; their squares are
$(1,3,6,10)$, $(1,3,5,8)$ and $(1,3,5,36/5)$, respectively.}
\label{portrait}\end{figure}
\FloatBarrier

In the figure the classical and quantum pitches first separate at the
third note. To account for this difference we begin with the coordinate
relations and the harmonic spaces they determine.

\section{Spheres and spherical harmonics}\label{three}
The coordinate functions on the ordinary sphere in $\mathbb R^N$
satisfy $\sum_i x_i^2=1$ and commute in pairs. Keeping the sphere
equation while relaxing commutation gives two further spheres. The
difference between them concerns the order of the letters in a
coordinate word.

\begin{defn}
The classical, half-liberated and free real spheres have universal
unital $C^*$-algebras generated by $x_i=x_i^*$ with
$\sum_i x_i^2=1$ and the additional relations
\[
\begin{array}{c|l}
\text{space}&\text{additional relations}\\[2pt]\hline
 S^{N-1}&x_ix_j=x_jx_i\\
 S^{N-1}_*&x_ix_jx_k=x_kx_jx_i\\
 S^{N-1}_+&\text{none}
\end{array}
\]
for all coordinate indices. We use $N$ for the number of coordinates.
\end{defn}
Since $0\le x_i^2\le1$, each generator is a contraction and the
universal algebras exist. We count coordinates in the same way for
the balls $B^N$. Unless specified otherwise we take $N\ge2$ for
spheres. The ball with one coordinate has the two-point sphere as
its boundary.

\begin{prop}
The 3 spheres have the same characters, parametrized by
$S^{N-1}$. Adding half-commutation and then commutation gives surjections
\[
 C(S^{N-1}_+)\to C(S^{N-1}_*)\to C(S^{N-1}),
\]
which induce the identity on this common character space.
\end{prop}
\begin{proof}
A character sends the generators to real scalars whose squares add to
one. Such scalars satisfy all the additional relations. Conversely every
ordinary sphere point gives a character on each algebra. The quotient
maps impose exactly the additional relations indicated above.
\end{proof}

Characters see only the ordinary sphere. In a matrix representation we
can instead take the expectation of each coordinate in the same unit
vector. For the Pauli matrices on $\mathbb C^2$ this gives the
smaller sphere in Figure~\ref{portrait}.

\begin{prop}\label{pauliportrait}
For the Pauli matrices
\[
 \sigma_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \sigma_2=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\qquad
 \sigma_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
\]
the assignment $x_i\to A_i=\sigma_i/\sqrt3$ defines a
2-dimensional representation of $C(S^2_+)$. Its pure-state
expectations $m_i=\langle A_i v,v\rangle$, for $\|v\|=1$,
range over the sphere $\sum_i m_i^2=1/3$.
\end{prop}
\begin{proof}
Each $\sigma_i$ is self-adjoint and has square $I$, so
$\sum_i A_i^2=I$. Every rank-one projection on $\mathbb C^2$ has the form
\[
 vv^*=\frac12(I+s\cdot\sigma),\qquad s\in\mathbb R^3,
\]
because $I,\sigma_1,\sigma_2,\sigma_3$ form a basis of the
self-adjoint matrices and $Tr(vv^*)=1$. The identity
$(s\cdot\sigma)^2=|s|^2I$ shows that this is a rank-one projection
exactly when $|s|=1$. Since $Tr(\sigma_i\sigma_j)=2\delta_{ij}$,
we obtain $m_i=Tr(vv^*A_i)=s_i/\sqrt3$. Every unit $s$ gives a
rank-one projection, proving that the whole expectation sphere occurs.
\end{proof}

To integrate coordinate words we use the orthogonal symmetries of each
sphere. Their matrix entries obey the same commutation rules as the
sphere coordinates.

\begin{defn}
The groups $O_N,O_N^*,O_N^+$ have fundamental matrices $U=(U_{ij})$
with self-adjoint entries, $UU^t=U^tU=1$, and respectively commutation,
half-commutation or no additional relations. Their coproduct is
\[
 \Delta(U_{ij})=\sum_k U_{ik}\otimes U_{kj},
\]
extended as a unital homomorphism.
\end{defn}
The free orthogonal quantum group $O_N^+$ was constructed in \cite{Wang}.
For the free unitary group and its representation theory see \cite{Ufree}.
The first row of an orthogonal matrix satisfies the sphere equation.
This lets us integrate words on each sphere by taking the Haar state
\cite{Woronowicz} on the corresponding group, as in \cite{BG}.

\begin{prop}\label{sphericaltrace}
The map $x_i\to U_{1i}$ defines a state $h$ on each sphere by restriction
of the Haar state. It is the invariant tracial state of \cite{BG}.
All coordinates have the same law, determined by their moments.
\end{prop}
\begin{proof}
The first row satisfies the sphere relation and the relevant commutation
rules, giving a homomorphism on the universal algebra. The orthogonal
quantum groups are of Kac type, so their Haar states are traces.
First-row invariance is the construction in \cite{BG}. Permutation
symmetry identifies the coordinate laws, and compact support makes their
moment problems determinate.
\end{proof}

The sphere equation fixes the second moment of a coordinate on all
three spheres. Its fourth moment already detects the passage from
commuting to half-commuting coordinates.

\begin{prop}\label{lowmoments}
For each sphere $h(x_1)=0$ and $h(x_1^2)=1/N$. In degree 4,
\[
 h_{class}(x_1^4)=\frac{3}{N(N+2)},\qquad
 h_*(x_1^4)=h_+(x_1^4)=\frac{2}{N(N+1)},
\]
with $h_{class},h_*,h_+$ denoting the respective invariant traces.
\end{prop}
\begin{proof}
Sign changes and $\sum_i x_i^2=1$ give the first 2 moments.
Normalizing a real Gaussian vector gives $x_1^2$ the beta law with
parameters $1/2,(N-1)/2$ in the classical case. Its second moment gives
the first displayed fourth moment.

For the half-liberated sphere take a uniform vector $w$ on the unit
sphere of $\mathbb C^N$ and use the matrix model
\[
 M(w_i)=\begin{pmatrix}0&w_i\\\bar w_i&0\end{pmatrix}.
\]
Integrated normalized matrix trace gives $h_*$ by \cite{BG,DFW}.
The matrices half-commute and $M(w_1)^2=|w_1|^2I$. Normalized complex
Gaussians give $|w_1|^2$ the beta law with parameters $1,N-1$.
Its second moment is the required value.

For the free sphere the two degree 4 pairing vectors have Gram matrix
\[
 G=\begin{pmatrix}N^2&N\\N&N^2\end{pmatrix}.
\]
Their coordinates against $e_1^{\otimes4}$ are both $1$. The pairing
formula of \cite{BG}, recalled in Proposition~\ref{pairingprojection},
gives $h_+(x_1^4)=(1,1)G^{-1}(1,1)^t=2/[N(N+1)]$.
\end{proof}

Taking these moments uses only the trace. Evaluation at a scalar point,
which we shall need for heat started at the pole, also depends on the
choice of $C^*$-completion.

\begin{defn}
The universal sphere algebra is specified by its generators and relations.
Write $A_u$ for the closure of its first-row image in $C_u(O_N^+)$,
and $A$ for the image in the spherical trace representation. Use the
corresponding groups for the classical and half-liberated spheres.
\end{defn}
The canonical maps go from the universal sphere algebra to $A_u$ and
then to $A$. Every ordinary sphere point gives a character of $A_u$:
complete it to the first row of an orthogonal matrix and evaluate there.
The trace is faithful on $A$. The north-pole character need not descend
to $A$, as Section~\ref{law} will show. All scalar-point heat laws below
are evaluated on $A_u$, before passage to the trace representation.

One familiar symmetry survives even before we take the trace. On $S^3$,
simultaneous rotation of its two complex coordinates gives the Hopf
fibration. The same rotations act on $S^3_+$, where one can describe
the fixed words explicitly. This example uses only the sphere equation.
Other quantum three-spheres arise from equations for the Chern character
of a unitary \cite{CDV}.

\begin{prop}\label{circlequotient}
On the ordinary $S^3\subset\mathbb C^2$, the map $z\to zz^*$ identifies
the quotient by common phase with $S^2$. On $S^3_+$, put
$z_1=x_1+ix_2$, $z_2=x_3+ix_4$. The rule $z_i\to e^{i\theta}z_i$
defines a circle action whose fixed algebra is the closed linear span
of words with equally many starred and unstarred letters.
\end{prop}
\begin{proof}
For a unit vector $z=(z_1,z_2)^t$, the matrix
\[
 P(z)=zz^*=\begin{pmatrix}|z_1|^2&z_1\bar z_2\\z_2\bar z_1&|z_2|^2\end{pmatrix}
\]
is the projection onto its line. Equality of these projections means
that the two vectors differ by a common phase. Write a trace-one
self-adjoint matrix as
$\frac12\,\left(\begin{smallmatrix}1+a&b+ic\\b-ic&1-a\end{smallmatrix}\right)$.
Its determinant is zero exactly when $a^2+b^2+c^2=1$, proving the
classical identification.

In the free case rotating each real coordinate pair preserves the sum
of its squares without using commutation. This gives an automorphism,
with inverse rotation by $-\theta$. The sphere relation becomes
\[
 \frac12\,\sum_{i=1}^2(z_i^*z_i+z_i z_i^*)=1.
\]
Averaging a word over the circle keeps it when its letter counts agree
and kills it otherwise. Polynomial density and continuity of averaging
give the stated closed span.
\end{proof}

Circle averaging selects words by the balance of starred and unstarred
letters. For the Laplacian we need a different decomposition, available
in every dimension. We group words by length and use the invariant
trace to remove their lower-degree components.

\begin{defn}
Let $V_r\subset L^2(h)$ be the span of coordinate words of length at most
$r$, with $V_{-1}=0$. The degree-$r$ harmonic space is
\[
 V_r^\circ=V_r\ominus V_{r-1},
\]
with orthogonality taken for the invariant trace.
\end{defn}
This is the filtration of \cite{BG}. On the ordinary sphere removing
traces from homogeneous polynomials gives the same spaces. On the free
sphere the positions of the contractions matter.

Let $V=\mathbb C^N$ with its usual basis. The matrix $U^{\otimes r}$ has entries
$U_{i_1j_1}\cdots U_{i_rj_r}$ in this order. For a vector $v$ in
$V^{\otimes r}$ we write $[v]_r=\langle U^{\otimes r}v,v\rangle$,
with the inner product linear in the first variable. Thus $[e_1]_1=x_1$ and
$[v\otimes e_1]_{r+1}=[v]_r x_1$.
In this tensor calculation $U$ denotes the free orthogonal matrix.

A noncrossing pairing joins ordered points in pairs by disjoint arcs
above a line. Its tensor has coordinate $1$ when the indices agree on
each pair and coordinate $0$ otherwise.

\begin{prop}\label{pairingprojection}
On the free orthogonal group, $(id\otimes h)U^{\otimes r}$ is the
orthogonal projection onto the span of the noncrossing pairing tensors.
If their columns form a matrix $B$, this projection is
\[
 B(B^*B)^{-1}B^*,
\]
for even $r$ and $N\ge2$; it is zero in odd degree.
\end{prop}
\begin{proof}
The pairing formula of \cite[Sections 2 and 4]{BG} identifies these
tensors with the Haar-invariant vectors. Haar averaging is the
orthogonal projection onto that space. The displayed matrix is the
projection onto the column span of $B$. In odd degree there are no
pairings.
\end{proof}

In degree two the only pairing tensor is $\eta=\sum_i e_i\otimes e_i$.
In degree four the two pairings $(12)(34)$ and $(14)(23)$ give the Gram
matrix used in Proposition~\ref{lowmoments}. In higher degrees we can
avoid inverting these matrices one by one. Every nonempty noncrossing
pairing has an innermost arc joining neighbors, so contracting adjacent
positions detects the traces we must remove.

\begin{defn}
Regard $\eta=\sum_i e_i\otimes e_i$ as a map from $\mathbb C$ to
$V\otimes V$. Put $H_0=\mathbb C$, $H_1=V$, and let $H_r$ be the common
kernel of the $r-1$ adjacent contractions on $V^{\otimes r}$.
Write $f_r$ for the orthogonal projection onto $H_r$.
\end{defn}
The basic contraction $\eta^*(e_i\otimes e_j)=\delta_{ij}$ is the
tensor analogue of taking a trace. A tensor in $H_r\otimes V$ is
already traceless in its first $r$ places. To project it onto $H_{r+1}$
only the last adjacent pair remains to be considered.

\begin{lem}\label{split}
Set $k_1=N$, $k_r=N-1/k_{r-1}$ for $r\ge2$. For $r\ge1$ define
\[
 T_r:H_{r-1}\to H_r\otimes V,\qquad
 T_r v=(f_r\otimes1)(v\otimes\eta).
\]
Then $T_r^*T_r=k_r1$ and we have
\[
 f_{r+1}=f_r\otimes1-k_r^{-1}T_rT_r^*
\]
on $V^{\otimes(r+1)}$. Writing $d_r=\dim H_r$, we also have
$d_0=1$, $d_1=N$, $d_{r+1}=Nd_r-d_{r-1}$ and $k_r=d_r/d_{r-1}$.
\end{lem}
\begin{proof}
Orthogonality gives $U^{\otimes2}\eta=\eta$ and
$\eta^*U^{\otimes2}=\eta^*$. Contractions, insertions and their kernel
projections therefore intertwine the tensor representations. Matrix
coefficients between orthogonal invariant summands consequently vanish.
On $H_r\otimes V$, contraction of the last two places takes values in
$H_{r-1}$, because all earlier contractions vanish. Its adjoint is $T_r$.
Its kernel is $H_{r+1}$. It remains to compute the squared length of $T_r$.
For $r=1$ it is the squared length of $\eta$, namely $N$.

For the induction write $A v=v\otimes\eta$ for $v\in H_{r-1}$. The
inductive projection formula gives
\[
 T_r^*T_r=A^*(f_r\otimes1)A
 =N1-k_{r-1}^{-1}A^*(T_{r-1}T_{r-1}^*\otimes1)A .
\]
The last compression is $1$. In fact $(T_{r-1}^*\otimes1)A v=v$,
viewed in $H_{r-2}\otimes V$. To see this, write
$v=\sum_j v_j\otimes e_j$. The projection onto $H_{r-1}$ fixes $v$,
and contracting $e_j$ with the first leg of
$\sum_i e_i\otimes e_i$ leaves $e_j$ on its second leg. This gives the
claimed identity and hence the recursion for $k_r$. For $N\ge2$ induction gives
$k_r>1$. Consequently $T_rT_r^*/k_r$ is the projection onto the orthogonal
complement of the kernel inside $H_r\otimes V$. Taking dimensions gives
$d_{r+1}=Nd_r-d_{r-1}$, and comparison with the recurrence for $k_r$
gives $k_r=d_r/d_{r-1}$.
\end{proof}

This is the Jones--Wenzl recursion in ordinary tensor notation.
The spaces $H_r$ live in tensor powers, while $V_r^\circ$ lives in
$L^2(h)$. Their matrix coefficients will give the spherical harmonics.

Fix the first coordinate $x_1$. In each degree there is a unique monic
orthogonal polynomial for its law. We seek its coefficients from the tensor
description alone. If $e=e_1$, the coefficient of $e^{\otimes r}$ is just
$x_1^r$. The vector
\[
 v_r=f_re^{\otimes r},\qquad v_0=1
\]
retains the part killed by every adjacent contraction. Since
$H_{r+1}\subset H_r\otimes V$, we have $v_{r+1}=f_{r+1}(v_r\otimes e)$.
The coefficient of the lower-degree term is determined by contracting
the last leg of $v_r$ against $e$.
\begin{lem}\label{cap}
Contraction of the last leg of $v_r$ against $e$ gives $c_r v_{r-1}$, where
\[
 c_1=1,\qquad c_{r+1}=1-c_r/k_r .
\]
Moreover $\|v_r\|^2=c_r\|v_{r-1}\|^2$.
\end{lem}
\begin{proof}
The assertion starts with $v_1=e$. Under the induction hypothesis,
$T_r^*(v_r\otimes e)=c_r v_{r-1}$. Lemma~\ref{split} therefore reads
\[
 v_{r+1}=v_r\otimes e-(c_r/k_r)T_rv_{r-1}.
\]
Apply $1\otimes\langle\cdot,e\rangle$ to the last leg. On $T_rv_{r-1}$
this leaves $f_r(v_{r-1}\otimes e)=v_r$, proving the recursion. Finally
$\|v_r\|^2=\langle v_{r-1}\otimes e,v_r\rangle$, which gives the norm
formula. In particular $0<c_r\le1$ by induction.
\end{proof}

\begin{prop}\label{poly}
The coefficient $[v_r]_r$ is a monic polynomial $p_r(x_1)$ of degree $r$.
These polynomials are orthogonal for the coordinate law and satisfy
\[
 p_0=1,\quad p_1=x,\qquad xp_r=p_{r+1}+\frac{c_r^2}{k_r}\,p_{r-1}
\]
for $r\ge1$. Moreover $p_r(x_1)\in V_r^\circ$.
\end{prop}
\begin{proof}
Decompose $v_r\otimes e=v_{r+1}+(c_r/k_r)T_rv_{r-1}$. The 2 summands
belong to orthogonal invariant subspaces. The coefficient of $T_rv_{r-1}$
is $k_r[v_{r-1}]_{r-1}$ because $T_r$ intertwines the representations and
$T_r^*T_r=k_r1$. Taking coefficients gives precisely the monic recurrence.
For $r>0$, $h([v_r]_r)=0$. Indeed every nonempty noncrossing pairing has
an adjacent pair, and $v_r$ is killed by the corresponding contraction.
The pairing projection above now applies. If $j<r$, iterating the
recurrence expands $x^jp_r$ in polynomials of index at least $r-j>0$.
Integrating gives zero, which proves orthogonality.

In fact $p_r(x_1)$ is orthogonal to every word of degree $j<r$, so it
belongs to $V_r^\circ$. In the integral of the product, the pairing projection
acts on $r+j$ places. In even total degree a noncrossing pairing must join
two of the first $r$ places, and an innermost such arc joins neighbors
within that block. Its contraction kills $v_r$. In odd total degree the
pairing projection vanishes. Thus the 1-variable orthogonality just
proved is also visible in the full sphere.
\end{proof}

The polynomial $p_r(x_1)$ gives one harmonic in degree $r$. To count all
the harmonics in that degree, we allow an arbitrary coefficient tensor
in $H_r$ in place of the one obtained from the first coordinate.

\begin{prop}\label{harmdim}
On the free sphere the map
\[
 H_r\to V_r^\circ,\qquad
 v\to p_v=\sum_{i_1,\ldots,i_r}v_{i_1\cdots i_r}
                    x_{i_1}\cdots x_{i_r}
\]
is a linear isomorphism. In particular $\dim V_r^\circ=d_r$, with
$d_0=1$, $d_1=N$ and $d_{r+1}=Nd_r-d_{r-1}$.
\end{prop}
\begin{proof}
The pairing argument just used shows that $p_v$ is orthogonal to every
word of smaller degree. Also the orthogonal complement of $H_r$ is the
sum of the images of adjacent insertions of $\eta$. Each insertion
becomes $\sum_i x_i^2=1$ in the polynomial algebra, so it gives a word
of degree $r-2$. Projecting the coefficient tensor of any word onto
$H_r$ therefore gives its highest-degree harmonic part. This proves
surjectivity.

For injectivity apply the degree-$2r$ Weingarten formula to
$h(p_v^*p_w)$. Any column pairing with a pair internal to either
block of $r$ places has an adjacent internal pair; its contraction kills
$v$ or $w$. The unique remaining noncrossing pairing joins the
two blocks in reverse order. Since the adjoint already reverses the
first word, its contribution is $\langle w,v\rangle$. All row
indices are $1$, so there is a scalar $w_r$ such that
\[
 h(p_v^*p_w)=w_r\langle w,v\rangle.
\]
This scalar is strictly positive. Indeed, for $v=v_r$ the first-row
coefficient $p_{v_r}$ equals $[v_r]_r=p_r(x_1)$: the invariant projection
$f_r$ can be applied to either side of the coefficient. Its squared norm
is positive by the monic recurrence, whose coefficients $c_r^2/k_r$
are strictly positive. Thus $w_r>0$, and the map is injective. The
recurrence for $d_r$ was obtained from Lemma~\ref{split}.
\end{proof}

In degree $2$ there is just one contraction, and its kernel is the orthogonal
complement of $\eta=\sum_k e_k\otimes e_k$. The projection formula gives
\[
 f_2(e_i\otimes e_j)=e_i\otimes e_j-\frac{\delta_{ij}}{N}\,\eta,
 \qquad p_{f_2(e_i\otimes e_j)}=x_ix_j-\frac{\delta_{ij}}{N}\,1 .
\]
Thus every off-diagonal word $x_ix_j$ is already harmonic. The diagonal
harmonics $x_i^2-1/N$ sum to zero by the sphere relation. Since the
$N^2$ projected words span a space of dimension $N^2-1$, this accounts
for every linear relation among them.

Monic normalization made the highest-degree term easy to track. For the
Laplacian it will be more convenient to give every latitude polynomial
the value one at the pole.

\begin{prop}\label{northrecurrence}
Put $Q_r=p_r/p_r(1)$, $a_{-1}=0$ and $a_r=d_r-a_{r-1}$. Then
$p_r(1)=\|v_r\|^2>0$, and
\[
 d_r xQ_r=a_rQ_{r+1}+a_{r-1}Q_{r-1},
\]
where the last term vanishes for $r=0$. In particular $Q_r(1)=1$.
\end{prop}
\begin{proof}
Evaluation at $x=1$ substitutes the identity for $U$, giving
$p_r(1)=\|v_r\|^2$. Lemma~\ref{cap} makes these values strictly
positive. Put $a_{r-1}=d_{r-1}c_r$ for $r\ge1$; its recursion gives
$a_r=d_r-a_{r-1}$. Divide the monic recurrence by $p_r(1)$ and use
$k_r=d_r/d_{r-1}$ to obtain the formula. Starting from $Q_0=1$ gives
\[
 Q_1(x)=x,\qquad Q_2(x)=\frac{Nx^2-1}{N-1}.
\]
These initial values also display the normalization directly.
\end{proof}

This is the spherical recurrence of \cite[Proposition 7.12]{DFW}.
It involves two ways of evaluating a coordinate polynomial. The group
identity gives its value at the pole, and Haar integration gives its
inner products. The next two sections use these to compute the
Laplacian eigenvalues and the stationary coordinate law, respectively.

\section{The spherical Laplacians}\label{lap}
In each harmonic degree we know a polynomial $Q_r$ of one coordinate
and its value at the pole. The intrinsic heat flow of \cite{DFW} is
determined by how fast these polynomials vary there.

\begin{defn}
Let $Q_r$ be the latitude polynomial normalized by $Q_r(1)=1$.
The intrinsic spherical Laplacian $L$ is the spectral operator
\[
 Lf_r=\lambda_rf_r,\qquad \lambda_r=Q_r'(1),\qquad f_r\in V_r^\circ,
\]
with domain given by $\sum_r\lambda_r^2\|f_r\|_2^2<\infty$.
\end{defn}
In this normalization $\lambda_0=0$ and $\lambda_1=1$. The Markov
generator is $-L$, so the heat equation is $\partial_s f=-Lf$.
It is instructive to compare this invariant operator with the
derivative obtained by following the circle action of
Section~\ref{three}. The latter acts on the coordinates themselves.

\begin{lem}\label{rotation}
Simultaneous rotation of the coordinate pairs on $S^{2m-1}_+$ has
infinitesimal generator $\delta(x)=-y$, $\delta(y)=x$ on each pair.
On the polynomial algebra,
\[
 h(\delta a)=0,\qquad \varphi(a,b)=h(a\,\delta b)
\]
defines an antisymmetric cyclic $1$-cocycle.
\end{lem}
\begin{proof}
The rotation preserves each sum $x^2+y^2$. Differentiating gives the
stated formulas and $\delta(x^2+y^2)=0$ by the Leibniz rule. Invariance
of $h$ gives $h(\delta a)=0$. Applying this to $ab$ and using the trace
property proves antisymmetry. A second application of the Leibniz rule
and cyclicity of $h$ gives
\[
 \varphi(ab,c)-\varphi(a,bc)+\varphi(ca,b)=0,
\]
which is the cocycle identity.
\end{proof}

The cocycle is an example of the differential calculus of group actions
\cite{CstarDiff,Cyclic}. Constructing it required choosing coordinate
planes to rotate. For spherical heat we impose invariance under the
whole orthogonal quantum group.

The homogeneous-space point of view in \cite{DFW} explains why a single
coordinate controls the calculation. The sphere polynomial algebra is the
first-row subalgebra of the orthogonal quantum group $G$. Its coproduct $\Delta$ has
one leg in that subalgebra, and an idempotent state on the group gives
the associated averaging maps. Averaging on both sides leaves the
polynomial algebra generated by $U_{11}$. For a free sphere this description
uses an idempotent state even though there is no corresponding quotient
by a stabilizer quantum subgroup \cite[Proposition 7.1]{DFW}. An invariant
transition therefore has one scalar multiplier per harmonic degree; its
value is read from the action on the latitude polynomial of that degree.

For the intrinsic heat flow the multiplier in degree $r$ is
$e^{-sQ_r'(1)}$. We shall need this flow both on the algebra containing
the pole character and on the algebra carrying the faithful trace.

\begin{prop}\label{intrinsicheat}
The operator $L$ is positive and $T_s=e^{-sL}$ extends to a strongly
continuous invariant unital completely positive semigroup on $A_u$ and
on $A$. It preserves $h$ and is symmetric on $L^2(h)$. Classically,
$L=-div\,grad/(N-1)$ and
\[
 \lambda_r^{cl}=\frac{r(r+N-2)}{N-1}
\]
for every degree $r$.
\end{prop}
\begin{proof}
Use the pair $(b,\nu)=(1,0)$ in \cite[Theorem 7.5]{DFW}. The
resulting polynomial semigroup acts on $V_r^\circ$ by
$e^{-sQ_r'(1)}$. Its construction in \cite[Sections 3--4]{DFW}
uses a convolution semigroup of states $\varphi_s$ on the group
polynomial algebra, starting at its spherical idempotent state.
These states extend to $C_u(O_N^+)$: in their GNS representations,
the orthogonal matrix relations bound every generator. Their left
convolution maps are therefore unital and completely positive. On the
first-row algebra the construction gives
\[
 T_s a=(\varphi_s\otimes id)\Delta(a),
\]
which preserves that algebra and hence its norm closure $A_u$.
At $s=0$ the idempotent averaging acts as the identity on $A_u$.
Polynomial density and contractivity give strong continuity.

Haar invariance gives $hT_s=h$. The Schwarz inequality implies
$h((T_sa)^*T_sa)\le h(a^*a)$, so the kernel of the trace
representation is preserved. The maps descend to $A$ and extend as
contractions on $L^2(h)$. Their real scalar multipliers make them
symmetric. Contractivity and $e^{-sQ_r'(1)}>0$ imply $Q_r'(1)\ge0$.
The other 2 spheres use the same argument. On the ordinary sphere the
unscaled positive Laplace--Beltrami operator has eigenvalues
$r(r+N-2)$; division by $N-1$ normalizes the first eigenvalue to $1$.
\end{proof}

Corollary 7.13 of \cite{DFW} expresses the free eigenvalues as sums
of quotients of dimension sums, and Corollary 7.14 gives linear bounds.
The following closed form evaluates those quotients and refines the
asymptotic estimate.

\begin{prop}\label{increment}
Write $g_r=\lambda_{r+1}-\lambda_r$ and suppose $N>2$. On all 3 spheres $g_0=1$.
For the higher increments we have
\[
 \begin{array}{ll}
 g_r^{cl}=1+2r/(N-1),&r\ge1,\\[3pt]
 g^*_{2m-1}=g^*_{2m}=1+2m/(N-1),&m\ge1,\\[3pt]
 g^+_{2m-1}=g^+_{2m}=\tanh((2m+1)u)/\tanh u,&m\ge1,
 \end{array}
\]
where $u>0$ is determined by $N=2\cosh(2u)$.
\end{prop}
\begin{proof}
The first formula follows from $g_r^{cl}=\lambda_{r+1}^{cl}-\lambda_r^{cl}$.
For the half-liberated sphere, Section~\ref{three} identifies the law
of the squared latitude $v=x^2$: its density is $(N-1)(1-v)^{N-2}$.
By symmetry the degree-$2m$ orthogonal polynomial is even and the
degree-$(2m+1)$ one is odd. They have the forms $P_m(x^2)$ and
$xP_m(x^2)$, with a different $P_m$ in each case. The resulting weights for $P_m$
are $w(v)=v^b(1-v)^{N-2}$ for $b=0,1$, respectively. Normalize
$P_m(1)=1$. The operator
\[
 f\to w^{-1}(v(1-v)wf')'
 =v(1-v)f''+[b+1-(N+b)v]f'
\]
preserves polynomial degrees and is symmetric by integration by parts,
since $v(1-v)w$ vanishes at both ends. Thus $P_m$ is an eigenvector.
Comparing leading coefficients gives its eigenvalue $-m(m+N+b-1)$.
At $v=1$ the second derivative drops out, giving
$P_m'(1)=m(m+N+b-1)/(N-1)$. Differentiating with respect to $x$ and using $\lambda_r=Q_r'(1)$ yields
\[
 \lambda^*_{2m}=\frac{2m(m+N-1)}{N-1},\qquad
 \lambda^*_{2m+1}=1+\frac{2m(m+N)}{N-1}
\]
These formulas recover \cite[Corollary 7.11]{DFW}, with $-\lambda_r^*$
as the eigenvalues of the Markov generator $-L$. Taking $g_r^*=\lambda_{r+1}^*-\lambda_r^*$
gives the second row.

For the free sphere differentiate the recurrence $d_rxQ_r=a_rQ_{r+1}+a_{r-1}Q_{r-1}$ at $1$. Since
$a_r+a_{r-1}=d_r$, $Q_r(1)=1$ and $Q_r'(1)=\lambda_r$, we obtain
\[
 a_rg_r^+=d_r+a_{r-1}g^+_{r-1},\qquad
 g_r^+=\frac{d_0+\cdots+d_r}{a_r},\qquad
 a_r=d_r-d_{r-1}+\cdots+(-1)^rd_0
\]
The first equation starts with $a_0g^+_0=1$.
To evaluate the quotient use $d_j=\sinh(2(j+1)u)/\sinh(2u)$. When
$r=2m-1$ the numerator and denominator are, respectively,
\[
 \frac{\sinh(2mu)}{\sinh(2u)}\cdot\frac{\sinh((2m+1)u)}{\sinh u},\qquad
 \frac{\sinh(2mu)}{\sinh(2u)}\cdot\frac{\cosh((2m+1)u)}{\cosh u}
\]
These equalities follow by summing the geometric progressions for the two
exponentials in each $d_j$. When $r=2m$ the same sums have common factor
$\sinh(2(m+1)u)/\sinh(2u)$ in place of $\sinh(2mu)/\sinh(2u)$.
Cancelling gives the last row.
\end{proof}

For $N>2$ the free gaps approach $\coth u$ exponentially fast.
Consequently their deviations from this limit contribute a finite
constant when summed over all degrees.

\begin{cor}\label{spectralgrowth}
For $N>2$, put $N=2\cosh(2u)$, $c_N=\coth u$ and
$l_N=\sum_{j\ge0}(g_j^+-c_N)$. Then
\[
 \lambda_r^+=c_Nr+l_N+O_N(e^{-2ur}),\qquad
 c_N=\sqrt{\frac{N+2}{N-2}}.
\]
The series defining $l_N$ converges absolutely. The classical and
half-liberated eigenvalues grow quadratically; for $N=2$ the free and
half-liberated spectra agree in every degree.
\end{cor}
\begin{proof}
Proposition~\ref{increment} and
$1-\tanh v=2/(e^{2v}+1)$ give
$g_j^+-c_N=O_N(e^{-2uj})$. Thus
\[
 \lambda_r^+-c_Nr-l_N=-\sum_{j\ge r}(g_j^+-c_N),
\]
and summing the geometric bound proves the stated error. The other
2 increment sequences grow linearly. At $N=2$ the squares of the
2 coordinates are central, so the free circle satisfies
half-commutation and has the half-liberated spectrum.
\end{proof}

There is a second way to put heat on the free sphere. One can start with
a central process on $O_N^+$ and restrict it to the first row. To compare
the two generators on the same clock we give both first eigenvalue one.

\begin{prop}
Let $U_0(s)=1$, $U_1(s)=s$ and
$U_{r+1}(s)=sU_r(s)-U_{r-1}(s)$. The central group process of
\cite{CFK}, restricted to the free sphere and normalized in degree 1,
has parameters $\lambda_r^{group}=NU_r'(N)/U_r(N)$. In degree 2,
\[
 \lambda_2^{group}=\frac{2N^2}{N^2-1},\qquad
 \lambda_2^+=\frac{2N}{N-1},
\]
so their degree-2 gap is $2N/(N^2-1)$. It tends to zero as
$N\to\infty$, as suggested in \cite[Remark 7.16]{DFW}.
\end{prop}
\begin{proof}
The restriction formula is \cite[Remark 7.16]{DFW}. The factor $N$
makes its first parameter equal to $1$. Substitute $U_2(s)=s^2-1$
for the group parameter and differentiate
$Q_2(x)=(Nx^2-1)/(N-1)$ for the intrinsic parameter.
\end{proof}

We use the intrinsic operator below. Its derivative at $1$ acts on
latitude polynomials. A Gaussian generating functional on the whole
group must satisfy $\gamma(abc)=0$ for $a,b,c\in\ker\epsilon$
\cite{Schurmann}. On $O_N^+$ this condition obstructs the construction
of spherical Brownian motion from a bi-invariant Gaussian functional
\cite[Theorem 3.23 and Remark 3.24]{DG}.
Indeed, every central Gaussian functional on $O_N^+$ vanishes for
$N\ge2$ \cite[Proposition 5.2]{FFS}. For the general Gaussian part
see \cite{GaussPart}.

The central process above is also called Brownian in the cutoff
literature. In the original group clock its first rate is $1/N$ and
the projected cutoff occurs at $N\log N/2$. The intrinsic spherical
cutoff occurs at $\log N/2$ \cite[Propositions 3.20 and 3.21]{FTW}.
To compute the intrinsic latitude kernel we now identify its stationary
measure.

\section{The invariant coordinate law}\label{law}
The pole normalization of the latitude polynomials gave the heat
eigenvalues. We now use their monic recurrence to identify the
equilibrium measure on the free sphere. Its support and its generating
function are what we need for the evolution of heat. We return to its
individual moments in Section~\ref{moments}.

Take $N>2$, let $-1<q<0$ satisfy $q+q^{-1}=-N$, and put
\[
 \beta=-q,\qquad W=\sqrt{N+2}\,x_N
\]
We use $w=z+z^{-1}$ to pass between symmetric Laurent polynomials on
the circle and ordinary polynomials on the interval $[-2,2]$.

Set $P_r(w)=(N+2)^{r/2}p_r(w/\sqrt{N+2})$, the monic orthogonal
polynomial for $W$.
\begin{lem}\label{jac}
We have
\[
 wP_r=P_{r+1}+b_rP_{r-1},\qquad
 b_r=\frac{(1-q^r)(1-q^{r+1})}{(1+q^r)(1+q^{r+1})}
\]
for $r\ge1$.
\end{lem}
\begin{proof}
Put $t=-q$. Solving the dimension recurrence gives
$d_r=t^{-r}(1-t^{2r+2})/(1-t^2)$. For the other factor in
Proposition~\ref{poly} we claim
\[
 c_r=\frac{1- q^{r+1}}{(1-q)(1+q^r)}.
\]
At $r=1$ the value is $1$. For the induction use
$1/k_r=t(1-q^{2r})/(1-q^{2r+2})$. This gives
$c_r/k_r=-q(1-q^r)/((1-q)(1+q^{r+1}))$, whose complement is the
claimed formula at $r+1$. Finally $b_r=(N+2)c_r^2/k_r$ and
$(N+2)t=(1-q)^2$. Cancelling factors proves the assertion.
\end{proof}
The two consecutive factors involving $q^r$ in $b_r$ suggest the
continuous $q$-ultraspherical polynomials. To identify the latitude
law we first match the monic recurrences, then determine the
orthogonality weight for our negative value of $q$.

\begin{defn}
Write
$(y;q)_\infty=\prod_{j\ge0}(1-yq^j)$ and
$(y;q)_r=\prod_{j=0}^{r-1}(1-yq^j)$. For $\beta=-q$, define
\[
 B(y)=\frac{(\beta y;q)_\infty}{(y;q)_\infty},\qquad
 G(z,t)=B(tz)B(t/z)=\sum_{r\ge0} C_r(z)t^r .
\]
Here $t$ is a scalar series variable, and the $C_r$ are the coefficients
of the generating function $G$.
\end{defn}
We keep the letter $\beta$ to show the origin of the 2 factors in $b_r$.
Each $C_r$ is a symmetric Laurent
polynomial in $z$, hence a polynomial in $w=z+z^{-1}$.
In the following calculations $|t|$ can be taken small enough for all series
to converge near the circles used.
\begin{lem}
The recurrence coefficient of $C_r$ is
\[
 \frac{(1-q^r)(1-\beta^2 q^{r-1})}
 {(1-\beta q^{r-1})(1-\beta q^r)}
\]
in monic normalization, for $r\ge1$.
\end{lem}
\begin{proof}
Shifting the product once gives $B(qy)/B(y)=(1-y)/(1-\beta y)$.
Consequently
\[
 (1-\beta wt+\beta^2t^2)G(z,qt)=(1-wt+t^2)G(z,t).
\]
Comparing terms of degree $r+1$ gives, with $C_{-1}=0$,
\[
 (1-\beta q^r)wC_r=(1-q^{r+1})C_{r+1}
                         +(1-\beta^2q^{r-1})C_{r-1}.
\]
The leading coefficient of $C_r$ is
$(\beta;q)_r/(q;q)_r$, by induction from $C_0=1$.
Dividing by the respective leading coefficients gives the stated result.
\end{proof}

Setting $\beta=-q$ recovers $b_r$, so the two monic polynomial families
agree. To recover the density of \cite{BCZ} from this identification we
need Rogers orthogonality for $-1<q<0$. We give the contour argument
because a square root of $q$ is then imaginary and the contour shift
includes a rotation.

\begin{thm}\label{rog}
The law of $W$ is the image under $z\to z+z^{-1}$ of normalized
Lebesgue measure on $\mathbb T$ weighted by
\[
 K(z)=\left|\frac{(z^2;q)_\infty}{(\beta z^2;q)_\infty}\right|^2,
 \qquad \beta=-q,
\]
and divided by its integral. Its monic orthogonal polynomials are the
continuous $q$-ultraspherical (Rogers) polynomials, namely the monic
normalizations of $C_r(w/2;-q\,|\,q)$.
\end{thm}
\begin{proof}
The lemma at $\beta=-q$ gives exactly Lemma~\ref{jac}. To identify the measure
it remains to prove orthogonality for the proposed weight. Away from the
unit circle use the meromorphic continuation
\[
 K(z)=\frac{(z^2;q)_\infty(z^{-2};q)_\infty}
 {(\beta z^2;q)_\infty(\beta z^{-2};q)_\infty}.
\]
Choose a square root $s$ of $q$, so $|s|<1$, and define the Rogers difference operator
\[
 A(z)=\frac{1-\beta z^2}{1-z^2},\qquad
 R_qf(z)=A(z)f(sz)+A(1/z)f(z/s).
\]
For a symmetric Laurent polynomial the apparent poles at $z=\pm1$ cancel.
First we check that $R_q$ is symmetric for the bilinear integral
$\oint f(z)g(z)K(z)\,dz/(2\pi iz)$. The product shift gives the identity
\[
 K(z)A(z)=K(sz)A(1/(sz)).
\]
In the term containing $f(sz)$ substitute $y=sz$. The resulting integrand
on the circle $|y|=|s|$ contains the product
\[
 f(y)g(y/s)K(y)A(1/y).
\]
The differential $dy/y$ is unchanged. Move this circle back
to $|y|=1$. The innermost boundary in this annulus contains the possible
poles $y^2=\beta$, exactly cancelled by $1-\beta/y^2$.
All remaining poles from that family satisfy $|y|<|s|$, and the reciprocal
family is outside the unit circle. At $y=\pm1$ the numerator of $K$ cancels
the pole of $A(1/y)$. Convergence of the products is uniform on compact
annuli away from their poles. Thus the adjoint of the first shift term is
the second shift term, proving symmetry.

Next, $C_r$ is an eigenfunction of $R_q$ with eigenvalue
$s^{-r}+\beta s^r$. Apply $R_q$ to $G(z,st)$ and divide by $G(z,t)$.
The product-shift identity reduces the calculation to
\[
 A(z)\frac{1-tz}{1-\beta tz}+A(1/z)\frac{1-t/z}{1-\beta t/z}
 =1+\beta\frac{1-tz}{1-\beta tz}\cdot\frac{1-t/z}{1-\beta t/z}.
\]
Clearing denominators verifies the identity using $A(z)+A(1/z)=1+\beta$
and $z A(z)+z^{-1} A(1/z)=\beta(z+z^{-1})$. Multiplying back gives
$R_qG(z,st)=G(z,t)+\beta G(z,qt)$, as required. The eigenvalues are distinct:
equality for $r\ne j$ would imply
$(s^r-s^j)(\beta-s^{-r-j})=0$, which is impossible by absolute values.
Symmetry therefore gives $\int C_rC_j K=0$ for $r\ne j$.

The measure obtained by normalizing $K$ and the law of $W$ now agree on
$C_0=1$ and vanish on every $C_r$ with $r>0$. These polynomials span
all polynomials. Both measures have compact support, which proves equality.
\end{proof}

The zeros of the circular weight and its limit as $q\to0$ can both
be read from the product. They give the support at fixed $N$ and the
limiting density as the number of coordinates grows.

\begin{prop}\label{coordlaw}
For $N>2$, the support of the latitude law and the reduced spectrum are
\[
 supp\left(law(x_N)\right)=\left[-\frac{2}{\sqrt{N+2}},\,
                              \frac{2}{\sqrt{N+2}}\right].
\]
The north-pole character does not descend to the reduced algebra, and
$\sqrt{N+2}\,x_N$ converges in law to the standard semicircle as
$N\to\infty$.
\end{prop}
\begin{proof}
The weight $K$ is positive on every open arc away from $1,-1$, so its
image has support $[-2,2]$. Faithfulness of the reduced trace identifies
this support with the coordinate spectrum. Its upper endpoint is less
than $1$, excluding the north-pole character. As $N\to\infty$, we have
$q\to0$ and uniform convergence of the products on the circle, with
$K(e^{i\theta})\to4\sin^2\theta$. The normalized image density is
$\sqrt{4-w^2}/(2\pi)$, giving the semicircular limit.
\end{proof}

At $N=2$ the parameter reaches $q=-1$, outside the product formula.
In this dimension the sphere relation itself gives a shorter route to
the law.

\begin{lem}\label{circlelaw}
The free and half-liberated circles coincide. Their coordinate law is
\[
 d\mu_2(x)=|x|\,dx,\qquad -1\le x\le1,
\]
so the squared coordinate is uniform on $[0,1]$.
\end{lem}
\begin{proof}
The relation $x_1^2+x_2^2=1$ makes both squares central. Every
3-letter word either equals its reversal or differs by moving a
square, proving half-commutation. The complex-sphere model in
Proposition~\ref{lowmoments} makes $x_1^2$ uniform on $[0,1]$.
Coordinate sign symmetry then gives the displayed density.
\end{proof}

We shall also recover this circle law from the limiting moments in
Section~\ref{moments}. For $N>2$ a source at the pole starts outside the stationary interval.
We now ask how long any mass can remain outside that interval.

\section{Heat and waves on the sphere}\label{pde}
Consider a source at latitude $x$. Under the intrinsic heat flow the
degree-$r$ latitude polynomial acquires the factor $e^{-s\lambda_r}$.
This gives all the polynomial moments of the temperature distribution
at time $s$. The completion $A_u$ matters here. Its scalar points
allow us to put the source anywhere in $[-1,1]$, including the part
of the interval outside the reduced spectrum.

\begin{prop}\label{latitudekernel}
For every $x\in[-1,1]$ and $s\ge0$, there is a unique probability
measure $K_s(x,dy)$ satisfying
\[
 \int Q_r(y)\,K_s(x,dy)=e^{-s\lambda_r}Q_r(x)
\]
for all $r$. We have $K_0(x,dy)=\delta_x$ and weak convergence to
$\mu_N$ as $s\to\infty$. Its first 2 ordinary moments are
\[
 e^{-s}x,\qquad \frac1N+e^{-2Ns/(N-1)}\left(x^2-\frac1N\right),
\]
respectively.
\end{prop}
\begin{proof}
Proposition~\ref{intrinsicheat} gives a unital completely positive
semigroup on $A_u$, preserving the latitude algebra because
$Q_r(x_N)\in V_r^\circ$. Choose an ordinary sphere point with last
coordinate $x$ and evaluate $T_s$ there. Positivity gives a probability
measure on the spectrum $[-1,1]$ of the latitude in $A_u$. Its moments
are the displayed multipliers and depend only on $x$. Polynomial approximation proves uniqueness and
the initial condition. Since $\lambda_r>0$ for $r>0$, the moments
converge to those of $\mu_N$, and compact support gives weak convergence.
Finally use $Q_1(y)=y$ and $Q_2(y)=(Ny^2-1)/(N-1)$.
\end{proof}

For heat released at the pole the mean is $e^{-s}$. As long as
$s<\log(1/a)$, this exceeds the stationary edge $a=2/\sqrt{N+2}$,
so some mass must still lie above $a$. To find its location and mass
we use the higher-degree moments, whose growth outside $[-a,a]$ is
quite different from their growth inside.

Fix $N>2$. Use $u$ and $c_N$ from Corollary~\ref{spectralgrowth}, so that
$q=-e^{-2u}$, $\beta=-q$, $a=1/\cosh u$ and $c_N=\coth u$. Put
\[
 x(v)=a\cosh v,\qquad
 \kappa=\frac{(\beta;q)_\infty}{(q;q)_\infty},\qquad
 A(v)=\kappa B(e^{-2v}) \quad(v>0)
\]
Here $x(u)=1$. Denote by $J_r(y)$ the polynomial $C_r(z)$ of
Section~\ref{law} written in the variable $y=a(z+z^{-1})/2$.
Thus $Q_r(y)=J_r(y)/J_r(1)$. Put
\[
 n_r=\int J_r(y)^2\,d\mu_N(y)
\]
\begin{lem}\label{exterior}
There is a number $n_\infty>0$ with $n_r=n_\infty+O(|q|^r)$.
Uniformly on $[-a,a]$ we have $|J_r|\le C_N(r+1)$. For each
$0<v\le u$ there exists $\rho_v<1$ such that
\[
 J_r(x(v))=A(v)e^{vr}+O_v(\rho_v^r),\qquad
 \lambda_r=c_Nr+l_N+O_N(e^{-2ur})
\]
as $r\to\infty$.
\end{lem}
\begin{proof}
The leading coefficient of $C_r$ in $z+z^{-1}$ is
$\kappa_r=(\beta;q)_r/(q;q)_r$. By the monic recurrence, consecutive
squared norms have ratio $b_r$ in monic normalization. Hence
$n_r=\kappa_r^2 b_1\cdots b_r$. Both $\kappa_r/\kappa$ and $b_r$ equal
$1+O(|q|^r)$, and all factors are positive. The norm assertion follows.
The identity $(1-\beta y)B(qy)=(1-y)B(y)$ gives
$B(y)=\sum_{j\ge0}\kappa_jy^j$. At $|z|=1$, the coefficient of $t^r$
in $B(tz)B(t/z)$ is therefore bounded by $(r+1)\sup_j\kappa_j^2$.

At $z=e^v$ the same product has a simple pole at $t=e^{-v}$, with
coefficient $A(v)$ in front of $(1-te^v)^{-1}$, since
$\lim_{y\to1}(1-y)B(y)=\kappa$. Every other possible pole has modulus at
least $\min(e^v,e^{2u-v})>1$. After subtracting the simple-pole term,
Cauchy's coefficient estimate on a circle of radius strictly between $1$
and that bound gives the stated remainder. The eigenvalue estimate is Corollary~\ref{spectralgrowth}.
\end{proof}

Outside the stationary interval, the leading term of $J_r(x(w))$ grows
like $e^{wr}$. Multiplication by the heat factor changes the exponent
to $(w-c_Ns)r$. As long as $w-c_Ns>0$, this is the growth of the
polynomials at another exterior point. Subtracting an atom at that
point leaves moments that can be summed on $[-a,a]$.

\begin{thm}\label{moving}
For the laws on $A_u$ from Proposition~\ref{latitudekernel}, suppose $x=x(w)$, with $0<w\le u$, and set $s_w=w/c_N$. For $0<s<s_w$,
write $v=w-c_Ns$. Then
\[
 K_s(x,dy)=m_w(s)\,\delta_{x(v)}(dy)+f_{s,x}(y)\,\mu_N(dy),
 \qquad m_w(s)=e^{-sl_N}\frac{A(w)}{A(v)}
\]
where $f_{s,x}$ is continuous on $[-a,a]$. For $s>s_w$ the full law
has a continuous density relative to $\mu_N$ on $[-a,a]$. For $x=-x(w)$ reflect the formula.
For $|x|\le a$ the full law has a continuous density for every $s>0$.
\end{thm}
\begin{proof}
The $J_r$-moment of $K_s(x,dy)$ is $e^{-s\lambda_r}J_r(x)$, since $J_r$ is a scalar multiple of $Q_r$.
For $s<s_w$, the leading term is $e^{-sl_N}A(w)e^{(w-c_Ns)r}$ by
Lemma~\ref{exterior}. Subtract from the moment the quantity
$m_w(s)J_r(x(v))$. Since $v=w-c_Ns$, the leading terms cancel.
The errors from the parameters $\lambda_r$ have order
$e^{(v-2u)r}$, hence the remaining moments $e_r$ decay exponentially.
Then
\[
 f_{s,x}(y)=\sum_{r\ge0}\frac{e_r}{n_r}\,J_r(y)
\]
converges uniformly on the stationary interval. Orthogonality gives
exactly the moments $e_r$. The equality of finite signed measures on
$[-1,1]$ follows from polynomial density. Positivity of $K_s$ implies
positivity of its continuous part and $0<m_w(s)\le1$. The stationary
measure is atomless by Theorem~\ref{rog}; this accounts for every atom.

If $s>s_w$, the original moments already decay exponentially. For
$|x|\le a$ they have order $O((r+1)e^{-sc_Nr})$ at each $s>0$. The same
series therefore works directly. Reflection follows from
$J_r(-y)=(-1)^rJ_r(y)$ and the symmetry of $\mu_N$.
\end{proof}

As $s\to s_w^-$, the moving point approaches $a$ and its mass tends
to zero because $A(v)\sim\kappa^2/(2v)$ as $v\to0^+$. At the
critical time the orthogonal moments no longer decay. We can still recover
the measure by summing the generating function at its boundary.

\begin{prop}\label{edge}
At $x=x(w)$ and $s=s_w$ the law is absolutely continuous with respect
to $\mu_N$. Its density near $y=a$ is a positive constant times
$(a-y)^{-1}$ to leading order. In particular it belongs to $L^1(\mu_N)$
and does not belong to $L^2(\mu_N)$. The assertion at the negative edge
follows by reflection.
\end{prop}
\begin{proof}
At the critical time $s=s_w$ the normalized coefficients satisfy
\[
 \frac{e^{-s_w\lambda_r}J_r(x(w))}{n_r}=c_w+O(\rho^r),\qquad
 c_w=\frac{e^{-s_wl_N}A(w)}{n_\infty}>0
\]
for some $0<\rho<1$. The exponentially small
terms give a uniformly convergent correction as in Theorem~\ref{moving}.
For the constant term multiply the $r$-th coefficient by $t^r$ with
$0<t<1$. With $y=a\cos\theta$ the corresponding sum is exactly
\[
 c_w B(te^{i\theta})B(te^{-i\theta})=c_w|B(te^{i\theta})|^2
\]
The stationary measure in $\theta$ is comparable to
$\sin^2\theta\,d\theta$ on $[0,\pi]$, since only the first numerator
factor of $K$ in Theorem~\ref{rog} vanishes. The pole at $z=1$ is removable in $(1-z)B(z)$; the remaining product
is continuous and nonzero on $|z|\le1$. Also
$|1-te^{i\theta}|^2=(1-t)^2+t|1-e^{i\theta}|^2$.
For $1/2\le t<1$ these facts give an integrable bound independent of $t$
after multiplication by the stationary weight. Dominated convergence
therefore identifies the limiting density as
$c_w|B(e^{i\theta})|^2$ plus the continuous correction. Integrating
against $J_r$ recovers the critical moments. At $\theta=0$ the first
term is equivalent to $c_w\kappa^2/|1-e^{i\theta}|^2$, while the
correction stays bounded. Since $|1-e^{i\theta}|^2=2(a-y)/a$, the
claimed asymptotic and both integrability assertions follow.
\end{proof}
For a source at the north pole, $w=u$. This gives an explicit time
at which the last exterior mass disappears and allows us to compare
that time across dimensions.

\begin{cor}\label{arrival}
For heat released at the north pole, let $b(s)$ be the location of
the moving atom. Then
\[
 s_*=u\tanh u,\qquad b'(0)=-1,\qquad
 s_*-\frac12\log N\to0
\]
as $N\to\infty$, with $N=2\cosh(2u)$.
\end{cor}
\begin{proof}
Theorem~\ref{moving} gives $s_*=u/c_N$ and
$b(s)=\cosh(u-c_Ns)/\cosh u$, where $c_N=\coth u$.
Differentiating gives $b'(0)=-c_N\tanh u=-1$. Also
\[
 u=\frac12\log\left(\frac{N+\sqrt{N^2-4}}2\right).
\]
Thus $u-\frac12\log N\to0$ and $u(1-\tanh u)\to0$, proving
the limit.
\end{proof}

The same arrival time is the Hilbert--Schmidt threshold for intrinsic
heat on the full space $L^2(h)$ of the free sphere when $N>2$.
Indeed, the squared Hilbert--Schmidt norm is finite exactly when
$\sum_{r\ge0}d_r e^{-2s\lambda_r}$ converges. By
Proposition~\ref{harmdim} and Corollary~\ref{spectralgrowth},
\[
 d_r=\frac{\sinh(2(r+1)u)}{\sinh(2u)},\qquad
 d_r e^{-2s\lambda_r}\sim
 \frac{e^{2u-2sl_N}}{2\sinh(2u)}e^{2(u-sc_N)r}.
\]
Thus the sum converges for $s>s_*=u/c_N$ and diverges for $0\le s\le s_*$.
At arrival its terms tend to a positive constant.

For $N=3$ the atom reaches the edge at time $0.21520$ to five decimal
places. Halfway there its height is $0.92044$ and its mass is $0.85968$.
The logarithmic asymptotic in the corollary concerns a different
limit, as $N$ grows. It gives the intrinsic cutoff scale of
\cite[Proposition 3.21]{FTW}. The group-character calculation in
\cite[Proposition 3.14]{FTW} and the random-walk interpretation in
\cite{Biane} suggest isolating the atom. For the latitude it is the
Rogers generating function that gives its trajectory and the density
at the time of arrival.

To pass from heat to waves we return to all the angular harmonics.
On an ordinary sphere these are restrictions of homogeneous harmonic
polynomials in the ambient coordinates. On the free sphere an angular
harmonic comes from an adjacent-traceless tensor. The following short
word explains why the ambient directional Laplacian of \cite{HMH}
gives a different test.

\begin{lem}
For $N\ge2$, adjacent-traceless homogeneous polynomials need not be
harmonic for the directional Laplacian
$\sum_i\partial_i^2p(x)[a,a]$ of \cite{HMH}, where $a$ is a further
noncommuting letter.
\end{lem}
\begin{proof}
The word $p=x_1x_2x_1$ is killed by both adjacent contractions, since
the neighboring indices differ. Differentiating twice in $x_1$ gives
$2ax_2a$, while the other second derivatives vanish. Thus the
directional Laplacian does not vanish on this word.
\end{proof}

For waves we use the intrinsic $L$ on these same angular spaces. A mode
which heat damps by $e^{-s\lambda_r}$ oscillates with angular frequency
$\sqrt{\lambda_r}$. The constant component has to be treated separately
because its initial velocity can be nonzero.

\begin{prop}\label{waveformula}
The kernel of $L$ in $L^2(h)$ consists of the constants. For initial
displacement $a=\sum_r a_r$ and velocity $b=\sum_r b_r$ with finitely
many harmonic components, the solution of $w''+Lw=0$ is
\[
 w(s)=a_0+sb_0+
 \sum_{r\ge1}\left(\cos(s\sqrt{\lambda_r})a_r+
       \frac{\sin(s\sqrt{\lambda_r})}{\sqrt{\lambda_r}}\,b_r\right),
\]
with $w(0)=a$ and $w'(0)=b$.
\end{prop}
\begin{proof}
All eigenvalues except $\lambda_0$ are strictly positive, proving the
kernel assertion. In each positive degree the equation is the scalar
oscillator equation; in degree zero it is $w_0''=0$. Solving these
finite-dimensional equations gives the formula and uniqueness.
\end{proof}

There is another way to pose a temperature question on the free sphere.
Take the space of $2$-dimensional representations of $C(S^2_+)$ and
assign an energy to each triple of coordinate matrices. Commutators
give an energy whose ground states have an ordinary geometric
interpretation. We use normalized matrix trace, with $tr(I)=1$.

\begin{defn}
For three self-adjoint $2\times2$ matrices $A=(A_1,A_2,A_3)$ satisfying
$\sum_i A_i^2=I$, their commutator energy is
\[
 E(A)=\sum_{i<j}tr([A_i,A_j]^*[A_i,A_j]).
\]
A ground state is a family with $E(A)=0$.
\end{defn}
At zero energy the matrices commute, so simultaneous diagonalization
produces two ordinary sphere points. Their angle extends to a continuous
observable on the whole matrix model.

\begin{prop}\label{matrixangle}
Write $A_i=a_iI+v_i\cdot\sigma$ in the Pauli basis. The sphere relation
and energy become
\[
 \sum_i(a_i^2+|v_i|^2)=1,\qquad
 \sum_i a_iv_i=0,\qquad E(A)=4\sum_{i<j}|v_i\times v_j|^2.
\]
The continuous function $C(A)=2\sum_i(tr(A_i))^2-1$ is the cosine
of the angle between the two sphere points at every ground state.
\end{prop}
\begin{proof}
Use $(v\cdot\sigma)(w\cdot\sigma)=(v\cdot w)I+
 i(v\times w)\cdot\sigma$. The scalar and vector parts of
$\sum_i A_i^2=I$ give the first 2 equations; the commutator identity
gives the third. At zero energy the vectors $v_i$ are collinear, so
write $v_i=b_i u$ with $|u|=1$, allowing $b=0$. The two joint
eigenvalue vectors are $a+b$ and $a-b$. Their squared norms equal one,
and their inner product is $|a|^2-|b|^2=2|a|^2-1=C(A)$.
\end{proof}

Thus $C(A)$ can be measured throughout the matrix model using only the
traces of its coordinates. At a ground state this measurement recovers
the angle through its cosine. To average $C(A)$ at positive temperature
one would also have to choose a reference measure for the Gibbs
distribution.

\section{The free ball and its invariant integrals}\label{ball}
Write a point of the free sphere in the order $(t,x_1,\ldots,x_N)$,
where $t=x_{N+1}$ is its height. After we forget $t$, the remaining
coordinates satisfy $\sum_i x_i^2\le1$. There are two questions about
this projection. Which operator families arise in this way, and what
integral do they inherit from the sphere? The first has a universal
algebraic answer. For the second, even the number of coordinates we
delete will matter.

\begin{defn}
The universal self-adjoint free ball has algebra
\[
 C(B^N_+)=C^*\left(1,x_1,\ldots,x_N\ \middle|\
     x_i=x_i^*,\ \sum_i x_i^2\le1\right).
\]
Its defect is $d=1-\sum_i x_i^2$.
\end{defn}
Each generator is a contraction, so the universal norm exists.
Reconstructing a height amounts to taking a self-adjoint square root
of the defect. Requiring the height to be positive makes this square
root unique. Allowing every choice leads to an amalgamated product.

\begin{prop}\label{amalg}
The universal algebra of the upper hemisphere $t\ge0$ is $C(B^N_+)$. The
universal algebra of the full sphere is the unital full amalgamated product
\[
 C(S^N_+)\simeq C(B^N_+)*_{C([0,1])}C([-1,1])
\]
where the coordinate function on $[0,1]$ is sent to $d$ in the ball
algebra and to $t^2$ in the interval algebra.
\end{prop}
\begin{proof}
Any point of the ball has the unique positive completion $t=\sqrt d$. For the full
sphere the amalgamation permits every self-adjoint completion $t$ with
$t^2=d$. All such heights are contractions. Thus a representation of either
side is precisely a choice of the same $N+1$ operators with the same
relation, giving inverse homomorphisms on generators. The two maps from
$C([0,1])$ are injective: scalar ball points realize every value of $d$,
and $t^2$ ranges over $[0,1]$. The substitutions $t=\pm\sqrt d$ give
the two hemisphere quotients and each splits the inclusion of $C(B^N_+)$.
\end{proof}

For scalar coordinates the two signs of $\sqrt d$ cover the sphere.
For operators, a self-adjoint square root can have both signs in a
single representation. Already on the circle this affects a commutator.

\begin{prop}
The hemisphere quotients do not jointly detect the commutator of the
two free-circle coordinates. Moreover, if
$J=\ker(C(B^1_+)\to C(S^0))$, then $\mathbb C1+J$ is not isomorphic to
$C(S^1_+)$. Thus ordinary boundary collapse does not recover the free
circle.
\end{prop}
\begin{proof}
For $0<a<1$, the sphere relation is satisfied by
\[
 x=a\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 t=\sqrt{1-a^2}\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Their commutator is nonzero. In either hemisphere $t=\pm\sqrt{1-x^2}$
is a function of $x$, so the commutator vanishes. Also
$C(B^1_+)=C([-1,1])$, making $\mathbb C1+J$ commutative, whereas the
matrix example proves that $C(S^1_+)$ is not.
\end{proof}

More generally, let $J$ be the ideal generated by $d$ in the ball
algebra. It is the kernel of restriction to the sphere, so the elements
of $\mathbb C1+J$ have scalar boundary value. Classically this algebra
describes $B^N/\partial B^N=S^N$. On the free circle the commutator
above distinguishes boundary collapse from adjoining a height.

The invariant trace allows us to ask what can be inferred about the
missing height from the retained coordinates. Write $\tau$ for the
spherical trace, $B=W^*(x_1,\ldots,x_N)$ in its von Neumann algebra,
and $E_B$ for the trace-preserving conditional expectation.

\begin{lem}\label{heightconditioning}
For every $f\in C([-1,1])$, the missing height satisfies
\[
 E_B(f(t))=\frac{f(\sqrt d)+f(-\sqrt d)}2,
\]
where $d=t^2=1-\sum_i x_i^2$.
\end{lem}
\begin{proof}
Reflection fixes $B$ pointwise and sends $t$ to $-t$. Testing against
$b\in B$ and using invariance gives $E_B(f(t))=E_B(f(-t))$.
The even part of $f(t)$ is the displayed function of $t^2=d$, which
already belongs to $B$ and is fixed by $E_B$.
\end{proof}

This determines every conditional moment of the height alone. Inserting
a ball coordinate between two heights also detects the order of the
factors. The free circle supplies an explicit joint law.

\begin{prop}\label{circlesigns}
In the invariant trace of the free circle the coordinates have joint law
\[
 (x,t)=(\sqrt{1-T}\,a,\sqrt T\,b)
\]
where $T$ is central, uniform on $[0,1]$ and classically independent of the
pair $(a,b)$. The signs $a,b$ are freely independent self-adjoint unitaries
of trace zero. In particular $\tau(xtxt)=0$ and $\tau(x^2t^2)=1/6$.
\end{prop}
\begin{proof}
The relation $x^2+t^2=1$ makes both squares central. Hence every
half-commutation relation $ijk=kji$ among the 2 generators holds:
a word of length three either agrees with its reversal or requires only
commutation with a square. We can use the half-liberated sphere integral
of \cite[Section 4]{BG}. Explicitly, take $(w_1,w_2)$ uniform on the
unit sphere of $\mathbb C^2$ and represent each coordinate by
\[
 M(w_j)=\begin{pmatrix}0&w_j\\\bar w_j&0\end{pmatrix}.
\]
The integrated normalized matrix trace gives the spherical moments: odd
words have trace zero, and in an even word the two diagonal entries are an
alternating product of $w_i,\bar w_j$ and its conjugate. Their integrals
agree by conjugation symmetry and are precisely the integrals in \cite{BG}.

Write $w_1=\sqrt{1-T}e^{i\alpha}$ and $w_2=\sqrt T e^{i\beta}$.
Normalizing two independent standard complex Gaussians shows that their
phases are independent and uniform, independently of $T$. Their squared
lengths before normalization are independent unit exponentials. The change
$(a_1,a_2)=(s(1-u),su)$ has Jacobian $s$, so the joint density becomes
$s e^{-s}\,ds\,du$, proving uniformity of $T$. The signs are
$M(e^{i\alpha}), M(e^{i\beta})$. Odd alternating words have zero trace
and the normalized matrix trace of an even alternating word of length $2k$
is $\cos(k(\alpha-\beta))$. It integrates to zero for $k\ge1$.
Every centered polynomial of either sign is a scalar multiple of that
sign, so these are all the freeness tests.
Finally $xtxt=T(1-T)abab$ has trace zero by freeness, while
$x^2t^2=T(1-T)$ has trace $\int_0^1u(1-u)\,du=1/6$.
\end{proof}
For example, the two words $xtxt$ and $x^2t^2$ have the same letters
and different integrals. In higher dimensions one encounters the same
ordering issue in conditional moments $E_B(tct)$, where $c$ is a word
in the retained coordinates. We return to the representations of the
free circle in Section~\ref{ballpde}, using the classification in
\cite[Proposition 4.1]{FB}.

We now consider integration on the ball in its own right. Write $h_N$
for the invariant trace on $S^{N-1}_+$, with coordinates $u_i$.
On the sphere the sum of their squares is fixed at one. On the ball
its value can vary, and orthogonal invariance leaves its law undetermined.

\begin{prop}\label{radialfreedom}
The rule $x_i\to\sum_j v_{ij}\otimes x_j$ defines an $O_N^+$
coaction on $C(B^N_+)$ fixing $R^2=\sum_i x_i^2$. Every probability
law on $[0,1]$ occurs as the law of $R^2$ in an invariant tracial state.
\end{prop}
\begin{proof}
Orthogonality gives
\[
 \sum_i\left(\sum_jv_{ij}\otimes x_j\right)^2
     =1\otimes\sum_jx_j^2.
\]
Thus the rule respects the ball relation and fixes $R^2$; its coaction
identity follows from the coproduct of $v$. For a prescribed scalar
random variable $T\in[0,1]$, independent of the spherical algebra,
use $x_i=\sqrt T\,u_i$. Integrating the spherical trace against the
law of $T$ gives an invariant trace and makes $R^2=T$.
\end{proof}

To select a volume we use the classical divergence theorem. For a
homogeneous polynomial $p$ of degree $k$, the radial vector field
$x\,p(x)$ has divergence $(N+k)p$ and outward flux $p$ on the unit
sphere. If both volume and surface area are normalized to probability,
their ratio introduces a factor $N$ on the boundary side. The resulting
identity makes sense for an ordered word because it uses only its
degree and its restriction to the sphere.

\begin{prop}\label{radialvol}
There is a unique state on $C(B^N_+)$ satisfying
$(N+k)\tau_{rad}(p)=Nh_N(p|_{S^{N-1}_+})$ for every homogeneous
polynomial $p$ of degree $k$. It is the invariant trace
\[
 \tau_{rad}(p)=N\int_0^1 r^{N-1}h_N(p(ru_1,\ldots,ru_N))\,dr
\]
Its odd moments vanish. In degree $2m$ each ordered moment equals the
corresponding sphere moment multiplied by $N/(N+2m)$.
\end{prop}
\begin{proof}
Sending $x_i$ to the continuous function $r\to ru_i$ respects the
ball relation. Composing the resulting homomorphism with the integral of
the fiber traces gives a state and proves traciality and invariance.
For homogeneous $p$ the scalar integral is $N\int_0^1r^{N+k-1}dr=N/(N+k)$.
Since polynomial words are norm dense, the identities determine the state.
\end{proof}
In this representation $R^2$ acts by multiplication by the scalar
function $r^2$. Commuting with the coordinates is an additional
relation imposed by the radial model, as one sees on two matrices.

\begin{lem}\label{noncentralradius}
For $N\ge2$, the element $R^2=\sum_i x_i^2$ is not central in
$C(B^N_+)$. In particular the radial representation is not faithful.
\end{lem}
\begin{proof}
On the disk take
\[
 x_1=\frac12\,\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 x_2=\frac12\,\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 R^2=\begin{pmatrix}1/2&0\\0&1/4\end{pmatrix}.
\]
These matrices satisfy the ball inequality and $[R^2,x_1]\ne0$.
Append zero coordinates for larger $N$. The same commutator vanishes
in every scalar radial model, proving the last assertion.
\end{proof}

A second classical construction of uniform volume is to retain the
first $N$ coordinates of a point uniformly distributed on the sphere
in $N+2$ coordinates. The same restriction makes sense for any
number $j$ of deleted coordinates on a free sphere.

\begin{prop}\label{projectedintegral}
Let $j\ge1$ and $M=N+j$. The first $N$ coordinates define an injection
$C(B^N_+)\to C(S^{M-1}_+)$. Restriction of $h_M$ gives an
$O_N^+$-invariant trace $\tau_{N,j}$. In the classical construction,
$j=2$ gives ordinary probability volume on the unit ball.
\end{prop}
\begin{proof}
Any ball representation extends to the sphere by putting back
$\sqrt{1-R^2}$ and $j-1$ zero coordinates; hence the homomorphism
is injective. The subgroup with block matrix $diag(v,I_j)$ acts by
the ball coaction on the visible coordinates, proving invariance.
For the classical assertion, normalize $N+2$ independent real Gaussians.
The retained squared length has beta parameters $N/2,1$, independently
of its uniform direction. These are precisely the radial ingredients
of ordinary ball volume.
\end{proof}

For a fixed word in the retained coordinates the two prescriptions
use the same noncrossing pairings. Projection changes the dimension
in their Gram matrix. Radial integration keeps the dimension $N$ and
contributes a scalar depending only on word length.

\begin{prop}\label{ballwg}
Let $P=NC_2(2m)$ and let $\delta_\pi(I)$ be the indicator of equality of the
2 indices on each pair of $\pi$. Set $G_d(\pi,\sigma)=d^{|\pi\vee\sigma|}$,
where the exponent counts components after superimposing the pairings.
For $I=(i_1,\ldots,i_{2m})$ with $i_l\le N$, write $x_I=x_{i_1}\cdots x_{i_{2m}}$.
Then
\[
 \tau_{N,j}(x_I)=\sum_{\pi,\sigma\in P}
       \delta_\pi(I)(G_{N+j}^{-1})_{\pi\sigma},\qquad
 \tau_{rad}(x_I)=\frac{N}{N+2m}\,\sum_{\pi,\sigma\in P}
       \delta_\pi(I)(G_N^{-1})_{\pi\sigma}
\]
The second inverse-matrix formula is for $N\ge2$. At $N=1$ its
spherical factor is the even moment $1$.
\end{prop}
\begin{proof}
In the first-row realization every row index is $1$, so the row pairing
conditions are automatic. The Gram projection of Section~\ref{three}
gives the first formula. At $N\ge2$ the sphere of dimension $N-1$ gives
the second by Proposition~\ref{radialvol}. At $N=1$ its coordinates are
the two scalar signs with equal weights. Reflection kills odd moments.
This use of the rectangular block requires only the ordinary spherical
Weingarten matrix. See also \cite{WH} for integration on homogeneous spaces.
\end{proof}
Codimension two is the classical prescription for uniform volume. To
compare it with the divergence prescription on the free ball, it
suffices to integrate powers of a single coordinate.

\begin{cor}\label{ballmoments}
For every $N\ge1$, both $\tau_{rad}$ and $\tau_{N,2}$ give
$x_1^2$ the integral $1/(N+2)$, whereas
\[
 \tau_{rad}(x_1^4)=\frac{2}{(N+1)(N+4)},\qquad
 \tau_{N,2}(x_1^4)=\frac{2}{(N+2)(N+3)},
\]
so these invariant traces are distinct.
\end{cor}
\begin{proof}
The sphere moments in $d$ coordinates are $1/d$ and $2/[d(d+1)]$.
For the radial integral multiply their values at $d=N$ by $N/(N+2)$
and $N/(N+4)$; for the projected integral set $d=N+2$. The resulting
fourth moments differ for every $N\ge1$. At $N=1$ they are $1/5$
and $1/6$, respectively.
\end{proof}

The fourth moments distinguish these two traces. One could still ask
whether a different distribution of the scalar radius would reproduce
the projected trace. Every such model makes $[R^2,x_1]$ vanish, so a
single mixed moment tests all radial distributions at once.

\begin{prop}\label{radiuscommutator}
For $N\ge2$, $j\ge1$ and $M=N+j$, the projected integral satisfies
\[
 \tau_{N,j}([R^2,x_1]^*[R^2,x_1])
 =\frac{2(N-1)j}{M(M+1)(M^2-2)}.
\]
It cannot be a mixture of scalar dilations of the spherical trace.
For $N=j=2$ the displayed value is $1/70$.
\end{prop}
\begin{proof}

To see this, use the tensors of Section~\ref{three} in $\mathbb C^M$, and put
\[
 w_k=\sum_{i=1}^k(e_i\otimes e_i\otimes e_1-
                         e_1\otimes e_i\otimes e_i)
\]
The corresponding first-row coefficient against $e_1^{\otimes3}$ is a
commutator. It vanishes for $w_M$ by the sphere relation. Contracting
the first 2 or the last two places of $w_k$ gives $(k-1)e_1$ or
$-(k-1)e_1$. Hence the same coefficient for $w_N$ is obtained from
$z=w_N-(N-1)w_M/(M-1)\in H_3$. Directly,
$\|z\|^2=2(N-1)j/(M-1)$. Apply the degree 6 Weingarten formula to the squared norm of the
coefficient of $z$. A column pairing containing an internal cap in either
block of three contracts adjacent legs of $z$ and gives zero. The only
survivor joins the two blocks in reverse order; the adjoint reverses the
first block, so its contribution is $\|z\|^2$. All row indices are $1$.
It remains to find the row sum of $G_M^{-1}$ at this pairing.

The 5 pairings of six points have 2 cyclic orbits. Two pairings use
three cyclically adjacent pairs, and the other three include the surviving
pairing. Denote the respective row sums of $G_M^{-1}$ by $b$ and $c$.
Using $G_M(G_M^{-1}\mathbf1)=\mathbf1$, count the loops against one
representative from each orbit to obtain
\[
 (M^3+M)b+3M^2c=1,\qquad 2M^2b+(M^3+2M)c=1
\]
For example the other pairing in the first orbit makes one loop with the
first representative, and each member of the second orbit makes two.
Solving gives $c=(M-1)/[M(M+1)(M^2-2)]$. Multiplication by $\|z\|^2$
gives the stated commutator moment. It is strictly positive, whereas
$R^2$ is central in every scalar radial model. Such models therefore
cannot realize this projected volume.
\end{proof}

For $M>2$ each retained coordinate has norm at most $2/\sqrt{M+2}$
in the projected trace, by Theorem~\ref{rog}. Thus evaluation at the
scalar point $x_1=1$ cannot pass to this completion. There is also a
question at the opposite end of the ball. Can the projected radius
come arbitrarily close to zero? When a single coordinate has been
deleted, its latitude law gives the answer.

\begin{prop}
For one deletion from $S^N_+$, with $N\ge2$, the retained radius has
support
\[
 supp\left(law_{\tau_{N,1}}(R)\right)=\left[\sqrt{\frac{N-1}{N+3}},\,1\right].
\]
Under the radial state $\tau_{rad}$ we have $P(R\le r)=r^N$ for $0\le r\le1$.
\end{prop}
\begin{proof}
We have $R^2=1-x_{N+1}^2$. Proposition~\ref{coordlaw} in $N+1$
coordinates gives the spectrum of $x_{N+1}$ as
$[-2/\sqrt{N+3},2/\sqrt{N+3}]$. Continuous spectral mapping and
faithfulness of the trace give the first formula. The radial integral
has density $N\rho^{N-1}$, whose integral up to $r$ is $r^N$.
\end{proof}

Deleting one coordinate therefore leaves a gap around the origin for
every $N\ge2$, and scaling the ball scales both endpoints of the radial
support. For the disk obtained by retaining two of four coordinates, the
corresponding question is whether $0\in supp\left(law_{h_4}(x_1^2+x_2^2)\right)$.
The first two moments computed in Section~\ref{moments} leave this open.

We can also vary the radius in the defining inequality itself.
Write $B^N_+(R)$ for the ball defined by $\sum_i x_i^2\le R^2$.

\begin{prop}
Every bounded self-adjoint family belongs to one of these balls. Its
least radius is $\|[x_1\ \cdots\ x_N]\|$, and scalar translation
by $a\in\mathbb R^N$ increases that radius by at most $|a|$.
For $R'\ge R$ there is a coordinate-preserving surjection
\[
 C(B^N_+(R'))\to C(B^N_+(R)),
\]
interpreted as restriction to the smaller ball.
\end{prop}
\begin{proof}
The row norm squared is $\|\sum_i x_i^2\|$, giving the least radius.
The triangle inequality for rows gives the translation bound.
A representation of the smaller ball satisfies the larger-radius
inequality, so universality gives the homomorphism. Its image contains
all coordinate generators, hence it is surjective.
\end{proof}

Varying the bound $R$ includes tuples with noncentral squared radius,
such as the one in Lemma~\ref{noncentralradius}. Scalar dilations of
sphere points alone would miss them. The restriction maps give an
inverse system of bounded pieces of free affine space, with a
pro-$C^*$ limit as in \cite{Loring}. In the algebraic description of
\cite[Section 1]{FB}, points are matricial, bounded or unbounded
representations of the free $*$-algebra
$\mathbb C\langle x_1,\ldots,x_N\rangle$ on self-adjoint generators.
The balls $B^N_+(R)$ exhaust its bounded representations.

\section{Radial geometry and Poisson extension}\label{radial}
For the divergence integral the representation $x_i(\rho)=\rho u_i$
puts all the angular variables on a single sphere and makes the radius
central. We can therefore prescribe boundary data at $\rho=1$ and ask
how each spherical harmonic extends to smaller radii. First we identify
the algebra in which continuity at the center is to be understood.

Throughout this section $N\ge2$. Let $A$ be the reduced algebra of one of
our 3 spheres $S^{N-1}$, with generators $u_i$ and faithful invariant
trace $h$. Write $\tau_{rad}$ for the radial state defined by the
formula of Proposition~\ref{radialvol} with this choice of $h$.

\begin{defn}
The radial completion and its coordinates are
\[
 B=\{F\in C([0,1],A)\mid F(0)\in\mathbb C1\},\qquad x_i(\rho)=\rho u_i,
\]
where $\rho$ is a scalar radius.
\end{defn}
An element is a continuous family of angular observables, with only a
scalar value at the center. All directions collapse there, while the
whole algebra $A$ remains at radius one. For the ordinary sphere this
is the usual closed ball.

\begin{prop}\label{radialcone}
The elements $x_i(\rho)=\rho u_i$ generate $B$. The state
\[
 \tau(F)=N\int_0^1\rho^{N-1}h(F(\rho))\,d\rho
\]
is faithful, and $B$ is the norm closure of the universal ball algebra
in the representation associated with $\tau_{rad}$. Evaluation at $1$
is a surjective homomorphism $B\to A$, whereas evaluation at $0$ takes
values in $\mathbb C$.
\end{prop}
\begin{proof}
The ball relation gives a homomorphism from the universal ball algebra
into $B$. Its image contains $\rho^2 1=\sum_i x_i^2$, and therefore
$\rho1$ and every continuous scalar function of $\rho$.
For a word $u_I=u_{i_1}\cdots u_{i_m}$ it contains $\rho^m u_I$.
If a scalar function $\phi$ vanishes near zero, multiplication by the
continuous function $\phi(\rho)/\rho^m$ shows that $\phi u_I$ also
belongs to the image. Polynomial approximation in $A$, followed by a
cutoff near zero, gives every element of $C_0((0,1],A)$. Adding the
constant function $1$ gives exactly $B$.

If $F\ge0$ and $\tau(F)=0$, the continuous function
$\rho\to h(F(\rho))$ vanishes for every $\rho>0$. Faithfulness of $h$
gives $F(\rho)=0$ there, and continuity gives $F(0)=0$. Thus $\tau$
is faithful. On a homogeneous word of length $m$, the formula for $\tau$
is the spherical integral multiplied by $N/(N+m)$. It is consequently
the radial state $\tau_{rad}$ specified above. The associated faithful
representation of the image identifies its norm closure with $B$.
Finally $\rho a$ has boundary value $a$ for every $a\in A$, proving
surjectivity at $1$.
\end{proof}

Two features of this completion enter the boundary problem. The
identity $\sum_i x_i^2=\rho^2 1$ makes the radius central, and evaluation
at $\rho=1$ takes values in the reduced spherical algebra. In the free
case the first property already forces a quotient of the universal ball
by Lemma~\ref{noncentralradius}.

To define energy, recall that our normalization $\lambda_1=1$ gives
$(N-1)L$ as the usual positive angular Laplacian on the classical
unit sphere. At radius $\rho$ the corresponding angular energy carries
the factor $\rho^{-2}$.

\begin{defn}
On the Hilbert space with norm
\[
 \|F\|_{2,B}^2=N\int_0^1\rho^{N-1}\|F(\rho)\|_2^2\,d\rho,
\]
define the radial energy by
\[
 E(F)=N\int_0^1\left(\|F'(\rho)\|_2^2+
 \frac{N-1}{\rho^2}\|L^{1/2}F(\rho)\|_2^2\right)\rho^{N-1}\,d\rho.
\]
Its domain consists of square-integrable functions locally absolutely
continuous in $L^2(h)$ on $(0,1]$, belonging to $Dom(L^{1/2})$
almost everywhere and having finite displayed energy.
\end{defn}
The radial volume weight vanishes at the center, where a finite-energy
function need not have a value. Near the outer
boundary the weight stays bounded away from zero. This gives a
boundary value in $L^2(h)$ even for data in the form domain.

\begin{lem}\label{energytrace}
Evaluation at $1$ defines a bounded map from $Dom(E)$, with its form
norm, to $L^2(h)$. More precisely,
\[
 \|F(1)\|_2^2\le C_N(\|F\|_{2,B}^2+E(F)),
\]
for a constant depending only on $N$.
\end{lem}
\begin{proof}
On $[1/2,1]$ the radial weight is bounded above and below. The
Hilbert-valued Sobolev trace estimate bounds $\|F(1)\|_2^2$ by the
integrals of $\|F\|_2^2$ and $\|F'\|_2^2$ there. These are
controlled by the displayed norm and energy.
\end{proof}

We can now impose zero boundary values by taking the kernel of this
trace map. Keeping the full form domain gives the other usual
realization of the same interior Laplacian.

\begin{prop}\label{radialform}
The energy $E$ is a densely defined closed quadratic form with
$E(F)\ge0$. It gives a symmetric, trace-preserving, completely positive
heat semigroup on the finite von Neumann algebra generated by $B$.
On smooth functions its interior differential expression is
\[
 L_BF=-F''-\frac{N-1}{\rho}\,F'+\frac{N-1}{\rho^2}\,LF.
\]
The operator associated with the full form has the natural Neumann
condition $F'(1)=0$, interpreted on smooth functions. Restricting the
form domain to $F(1)=0$ gives the Dirichlet realization of the same
interior expression.
\end{prop}
\begin{proof}
Expand $F$ in the orthogonal degree spaces of $L^2(h)$. Its norm and
energy are sums of scalar radial norms and energies, with one copy for
each vector in each degree. The derivative form and multiplication by
$\rho^{-2}$ are closed; their sum is closed on their common domain.
Equivalently, convergence in the form norm gives convergence in ordinary
Sobolev norm on every $[\epsilon,1]$ and convergence of the weighted
derivative and angular terms. The local limits agree, and recover the
stated domain. Functions with finitely many angular degrees and smooth
radial coefficients supported away from zero are dense in $L^2(B,\tau)$.
This proves density and closedness.

For later use, the form can be approximated by finite angular sums whose
nonconstant coefficients vanish near zero and whose scalar coefficient
is constant there. To see this, first truncate the degree expansion.
For a fixed degree $k>0$, the angular term controls
$\int_0^1\rho^{N-3}\|F_k\|_2^2\,d\rho$. A cutoff with derivative
bounded by $C/\rho$ on $[\epsilon,2\epsilon]$ therefore has vanishing
error as $\epsilon\to0$. The scalar coefficient can first be truncated
to a bounded function. For $N>2$ the cost of a cutoff at the center is
$O(\epsilon^{N-2})$. For $N=2$ use a logarithmic cutoff on
$[\epsilon^2,\epsilon]$; its cost is $O(1/|\log\epsilon|)$.
Ordinary smooth approximation on the remaining interval finishes the
argument. The same approximation can preserve a zero boundary value
at $1$.

We give the positivity argument as well. The spherical heat semigroup
is symmetric and completely positive, so its energy decreases under
clipping a self-adjoint element to $[0,1]$, at every matrix level.
This is the Dirichlet-form correspondence recalled in \cite{Cip}.
The radial derivative energy has the same property. Indeed, for
self-adjoint elements $a,b$ in a finite tracial algebra and a real
function $\phi$ with Lipschitz constant at most one,
\[
 \|\phi(a)-\phi(b)\|_2\le\|a-b\|_2.
\]
One can verify this inequality with the commuting left and right spectral
resolutions of $a$ and $b$ on $L^2$: integrate
$|\phi(s)-\phi(t)|^2\le|s-t|^2$ against their positive joint measure
at the vector $1$. Difference quotients give the derivative assertion.
Integrating both inequalities proves the clipping property for $E$ and
for every matrix amplification. Its closed form therefore generates a
completely positive Markov semigroup. Since $1\in Dom(E)$ and $E(1)=0$,
the semigroup is unital; symmetry then gives preservation of $\tau$.

Finally, integration by parts on the smooth functions just described
gives
\[
 E(F,G)=\tau((L_BF)^*G)+N h(F'(1)^*G(1)).
\]
The term at zero vanishes. This identifies the interior expression and
the natural condition at $1$. The boundary estimate makes the zero-boundary
subspace closed in form norm, giving the Dirichlet realization.
\end{proof}

On the ordinary ball this is the positive Laplacian in polar
coordinates. On all three balls the radial derivative terms are the
same, so the difference in their interior equations enters through
the angular eigenvalues. For harmonic extension we prescribe the
value at radius one and allow the normal derivative there to be
determined by the solution.

\begin{defn}
An element $F\in B$ is harmonic in the interior if
\[
 N\int_0^1\rho^{N-1}h(F(\rho)^*L_BG(\rho))\,d\rho=0
\]
for every smooth $G$ with compact support in $0<\rho<1$ and finitely
many angular degrees.
\end{defn}
For smooth functions this is the equation $L_BF=0$. Projecting onto one
angular degree reduces the weak equation to an ordinary differential
equation.

\begin{lem}\label{radialroots}
For $f_k\in V_k^\circ$, the bounded radial harmonic solution with
boundary value $f_k$ is $\rho^{\alpha_k}f_k$, where
\[
 \alpha_k=\sqrt{\frac{(N-2)^2}{4}+(N-1)\lambda_k}-\frac{N-2}{2}.
\]
We have $\alpha_0=0$, $\alpha_1=1$, $\alpha_2=2$.
\end{lem}
\begin{proof}
For $F(\rho)=v(\rho)f_k$, the equation becomes
\[
 v''+\frac{N-1}{\rho}\,v'-\frac{(N-1)\lambda_k}{\rho^2}\,v=0.
\]
The trial power $\rho^\alpha$ gives
$\alpha(\alpha+N-2)=(N-1)\lambda_k$. Its larger root is the
displayed value. For $k>0$, the other solution is
$\rho^{-\alpha_k-N+2}$ and is unbounded at zero. In degree zero the
solutions are $1,\rho^{2-N}$ for $N>2$ and $1,\log\rho$ for $N=2$.
Boundedness again leaves only the constant. The first 3 roots follow
from $\lambda_0=0$, $\lambda_1=1$, $\lambda_2=2N/(N-1)$.
\end{proof}

Boundedness at the center has selected one power $\rho^{\alpha_k}$ in
each degree. Writing $\rho=e^{-t}$ turns these powers into semigroup
multipliers $e^{-t\alpha_k}$. To extend arbitrary continuous boundary
data, we need the resulting operators to act on $A$ as well as on
$L^2(h)$.

\begin{defn}
Put $b=(N-2)/2$. The boundary operator and its semigroup are
\[
 L_{\partial}=\sqrt{b^2+(N-1)L}-b,\qquad P_t=e^{-tL_{\partial}},
\]
with square root defined by spectral calculus on $L^2(h)$.
\end{defn}
The eigenvalue of $L_{\partial}$ on $V_k^\circ$ is precisely the radial
exponent $\alpha_k$. The extension method for functions of a Laplacian
\cite{KM,SSV} suggests writing $P_t$ as an average of spherical heat
operators. Positivity of the averaging measure will then give positivity
at every matrix level.

\begin{lem}\label{heatmixture}
For $b\ge0$, $x\ge0$ and $t>0$, we have
\[
 e^{-t(\sqrt{b^2+x}-b)}=
 \frac{te^{bt}}{2\sqrt\pi}\,\int_0^\infty
 v^{-3/2}e^{-t^2/(4v)-b^2v}e^{-vx}\,dv.
\]
The measure multiplying $e^{-vx}$ is a probability measure. Consequently
\[
 P_t=\frac{te^{bt}}{2\sqrt\pi}\,\int_0^\infty
 v^{-3/2}e^{-t^2/(4v)-b^2v}T_{(N-1)v}\,dv
\]
is an average of unital completely positive maps on $A$.
\end{lem}
\begin{proof}
Put $I(a)=\int_0^\infty e^{-z^2-a^2/z^2}\,dz$ for $a\ge0$.
For $a>0$, differentiation and $w=a/z$ give $I'(a)=-2I(a)$.
Since $I(0)=\sqrt\pi/2$ and monotone convergence gives continuity
at zero, $I(a)=(\sqrt\pi/2)e^{-2a}$. Substituting
$v=t^2/(4z^2)$ in the stated integral and taking
$a=t\sqrt{b^2+x}/2$ proves the identity, including $b=x=0$.
At $x=0$ the integral is one. Apply spectral calculus with $x=(N-1)L$.
The probability integral converges in norm on each element of $A$, since
the spherical heat maps are contractions. Positivity at every matrix
level and preservation of the unit pass through the integral.
\end{proof}

For $0<\rho<1$ the choice $t=-\log\rho$ now gives a contraction on
$A$. To obtain an element of the closed ball algebra $B$, we must
also identify its limits at the center and at the boundary.

\begin{thm}\label{poissonmap}
There is a unital completely positive map $H:A\to B$ given by
\[
 (Hf)(\rho)=P_{-\log\rho}f\quad(0<\rho\le1),\qquad
 (Hf)(0)=h(f)1.
\]
It has boundary value $(Hf)(1)=f$, reproduces the coordinates
$H(u_i)=x_i$, and is the unique norm-continuous extension harmonic in
the interior. On a finite harmonic expansion it is
\[
 (Hf)(\rho)=\sum_k\rho^{\alpha_k}f_k,
\]
with $f_k\in V_k^\circ$.
\end{thm}
\begin{proof}
The integral formula proves complete positivity, preservation of $1$
and contractivity for every $P_t$. Its action on a polynomial is the
finite sum of its harmonic components multiplied by $e^{-t\alpha_k}$.
Consequently $P_tf\to f$ in norm as $t\to0$, and $P_tf\to h(f)1$ in
norm as $t\to\infty$, first for polynomials and then for every $f\in A$
by contractivity and polynomial approximation. This proves continuity
at both ends and shows that $Hf\in B$. Positivity in $M_m(B)$ is tested
at each radius, so $H$ is completely positive. Since $\alpha_1=1$,
the formula for the coordinates follows.

For general $f\in A$, the spectral expansion converges in $L^2(h)$.
On each compact subinterval of $0<\rho<1$, the factors
$\rho^{\alpha_k}$ dominate every fixed power of $\lambda_k$.
The series can therefore be differentiated in $L^2$ and satisfies the
radial equation in each degree. In particular it is harmonic in the weak
sense, tested against smooth functions with compact radial support and
finitely many angular degrees.

Conversely, let $F\in B$ be weakly harmonic with boundary value $f$.
Projection onto each finite-dimensional space $V_k^\circ$ gives the
radial differential equation derived above.
Its distributional solutions are the two displayed radial solutions.
Boundedness at zero excludes the singular one, including the logarithm
when $N=2,k=0$. The boundary value fixes the remaining coefficient to
$f_k$. Completeness of the degree decomposition gives $F=Hf$ in $L^2$
at each radius, hence in $A$ by faithfulness of $h$.
\end{proof}

The heat average preserves the spherical mean at each radius. Its
pointwise order bound and its integrated $L^2$ bound describe the
size of the extension for continuous and square-integrable data.

\begin{cor}\label{poissonbounds}
If $0\le f\le1$ in $M_m(A)$, then $0\le Hf\le1$ in $M_m(B)$.
At every radius $h(Hf(\rho))=h(f)$, hence $\tau(Hf)=h(f)$.
The extension also defines a contraction on $L^2$ boundary data, with
\[
 \|Hf\|_{2,B}^2=N\sum_k\frac{\|f_k\|_2^2}{2\alpha_k+N}
 \le\|f\|_2^2,
\]
for every $f\in L^2(h)$.
\end{cor}
\begin{proof}
The maximum principle follows from unital complete positivity.
Each spherical heat map preserves $h$, so its probability mixture does
too. For finite harmonic sums, orthogonality and integration of
$\rho^{2\alpha_k+N-1}$ give the displayed norm formula. Completion
extends it to all $L^2$ data, and $\alpha_k\ge0$ gives contractivity.
\end{proof}

Every $L^2$ boundary value thus has a square-integrable extension.
Requiring finite energy places a stronger condition on its
higher-degree components. We can read the exact weight from the
energy of a single radial power.

\begin{thm}\label{dirichletprinciple}
The boundary values of $Dom(E)$ are exactly the functions
$f\in Dom(L_{\partial}^{1/2})$. For every such $f$, the unique extension
of least energy is $Hf$, and
\[
 E(Hf)=N\sum_k\alpha_k\|f_k\|_2^2
      =N\|L_{\partial}^{1/2}f\|_2^2.
\]
More precisely, every $F\in Dom(E)$ with $F(1)=f$ satisfies
\[
 E(F)=E(Hf)+E(F-Hf),
\]
so equality in the minimum occurs only at $F=Hf$.
\end{thm}
\begin{proof}
For a smooth coefficient $v$ in degree $k$, constant near zero when
$k=0$ and zero there otherwise, completing a square gives
\[
 \int_0^1\left(\|v'\|_2^2+
       \frac{(N-1)\lambda_k}{\rho^2}\|v\|_2^2\right)\rho^{N-1}\,d\rho
 =\alpha_k\|v(1)\|_2^2+
 \int_0^1\left\|v'-\frac{\alpha_k}{\rho}\,v\right\|_2^2
       \rho^{N-1}\,d\rho.
\]
The cross term is integrated by parts, and the coefficient identity is
$\alpha_k^2+(N-2)\alpha_k=(N-1)\lambda_k$. There is no contribution
at zero. Sum over the degrees and use the form approximation from
Proposition~\ref{radialform}. Continuity of the boundary trace and
closedness of the weighted degree sum show that every boundary value
satisfies
\[
 N\sum_k\alpha_k\|f_k\|_2^2\le E(F).
\]
This proves one inclusion in the asserted boundary space.

For a finite harmonic expansion, direct substitution of
$v(\rho)=\rho^{\alpha_k}f_k$ gives
\[
 N\int_0^1(\alpha_k^2+(N-1)\lambda_k)
        \rho^{2\alpha_k+N-3}\,d\rho=N\alpha_k
\]
when $k>0$; the constant mode has zero energy. Thus the asserted formula
holds for finite sums. If $\sum_k\alpha_k\|f_k\|_2^2<\infty$, their
extensions converge in the form norm by this identity and the preceding
$L^2$ estimate. The limit has boundary value $f$, proving the reverse
inclusion and the energy formula.

For a smooth zero-boundary function $G$, integration by parts against
$\rho^{\alpha_k}f_k$ gives $E(Hf,G)=0$, first for finite sums.
Approximation in the form norm gives the same identity for every
$G\in Dom(E)$ with $G(1)=0$. Apply it to $G=F-Hf$ to obtain the
Pythagorean identity. A zero-energy function has zero radial derivative
and only a constant angular component. Its zero boundary value makes it
zero, which proves uniqueness.
\end{proof}

The factor $N$ in the minimum energy comes from the normalized radial
density $N\rho^{N-1}$ at $\rho=1$, just as in the divergence identity
of Section~\ref{ball}. For a single harmonic the outward derivative of
$\rho^{\alpha_k}f_k$ at that radius is $\alpha_k f_k$. Passing from
one harmonic to general $L^2$ data identifies the domain of the
Dirichlet-to-Neumann operator.

\begin{prop}\label{normalderiv}
For $f\in L^2(h)$ the derivative $\partial_\rho Hf(\rho)$ has an
$L^2$ limit as $\rho\to1^-$ exactly when $f\in Dom(L_{\partial})$.
In that case the limit is $L_{\partial}f$. Moreover,
\[
 L_{\partial}^2+(N-2)L_{\partial}=(N-1)L
\]
on $Dom(L)$, and $P_tf=Hf(e^{-t})$.
\end{prop}
\begin{proof}
The derivative multiplier is $\alpha_k\rho^{\alpha_k-1}$.
For $k>0$ we have $\alpha_k\ge1$, so its absolute value is bounded
by $\alpha_k$ near $1$ and converges to that value. Dominated
convergence gives the limit when $\sum_k\alpha_k^2\|f_k\|_2^2$
is finite. Conversely, an $L^2$ limit has degree-$k$ component
$\alpha_k f_k$, forcing this sum to be finite. The quadratic relation
holds on each degree by Lemma~\ref{radialroots}; spectral calculus
gives the stated operator identity and its domain. The last assertion
is the defining formula for $H$.
\end{proof}

A homogeneous word of length $k$ acquires the radial power $\rho^k$
under $x_i=\rho u_i$. The quadratic identity now lets us ask when
this algebraic extension of a degree-$k$ harmonic is itself harmonic
in the ball.

\begin{prop}\label{firstnonpolynomial}
On the classical ball $\alpha_k=k$ in every degree. On the half-liberated
and free balls the Poisson extension agrees with the usual homogeneous
extension in degrees zero, one and two, but in degree 3
\[
 \alpha_3=\frac{\sqrt{N^2+8N+8}-N+2}{2},\qquad 2<\alpha_3<3.
\]
The extension of a nonzero degree 3 boundary harmonic is therefore
not a polynomial in the ball coordinates, for every $N\ge2$.
\end{prop}
\begin{proof}
The classical eigenvalue is $k(k+N-2)/(N-1)$, and substitution in the
quadratic relation gives $\alpha_k=k$. All 3 spectra have
$\lambda_0=0$, $\lambda_1=1$ and $\lambda_2=2N/(N-1)$, giving
$\alpha_0=0$, $\alpha_1=1$, $\alpha_2=2$. On each of the other two
spheres the third eigenvalue is $(3N+1)/(N-1)$. The root is the displayed
one. Since $2N<3N+1<3N+3$ for $N\ge2$, monotonicity of
$\alpha(\alpha+N-2)$ on $[0,\infty)$ places it strictly between $2$ and $3$.

A polynomial in $x_i=\rho u_i$ has, after projection onto a fixed angular
degree, a finite sum of integer powers of $\rho$ with vector coefficients.
A nonzero coefficient times $\rho^{\alpha_3}$ cannot have this form.
For instance apply a linear functional which does not vanish on that
coefficient and use the linear independence of distinct real powers on
$(0,1)$. This proves the last assertion.

In degree 2 the extension is especially transparent:
\[
 H(u_i u_j)=\rho^2(u_i u_j-\delta_{ij}/N)+\delta_{ij}/N
          =x_i x_j+\frac{\delta_{ij}}N(1-\rho^2).
\]
This follows by separating the constant and degree 2 components.
\end{proof}

The degree-two formula will reappear as a polynomial lift to the
universal ball in Section~\ref{ballpde}. In degree three the radial
solution already requires a noninteger power. The effect of the exponent
is visible in Figure~\ref{attenuation}, where we fix a degree-eight
mode of unit boundary amplitude on each of the three balls with $N=3$.
At a given interior radius the free mode retains the largest amplitude,
since it has the smallest angular eigenvalue.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10cm,y=4.2cm,font=\small]
\draw[->] (0,0)--(1.06,0) node[right] {$\rho$};
\draw[->] (0,0)--(0,1.10) node[above] {$\rho^{\alpha_8}$};
\foreach \x in {.25,.5,.75,1} {\draw (\x,0)--(\x,-.018) node[below] {$\x$};}
\foreach \y in {.5,1} {\draw (0,\y)--(-.008,\y) node[left] {$\y$};}
\draw[black,dashed,line width=.9pt] plot coordinates {(0.000,0.000000) (0.025,0.000000) (0.050,0.000000) (0.075,0.000000) (0.100,0.000000) (0.125,0.000000) (0.150,0.000000) (0.175,0.000001) (0.200,0.000003) (0.225,0.000007) (0.250,0.000015) (0.275,0.000033) (0.300,0.000066) (0.325,0.000124) (0.350,0.000225) (0.375,0.000391) (0.400,0.000655) (0.425,0.001064) (0.450,0.001682) (0.475,0.002591) (0.500,0.003906) (0.525,0.005771) (0.550,0.008373) (0.575,0.011949) (0.600,0.016796) (0.625,0.023283) (0.650,0.031864) (0.675,0.043095) (0.700,0.057648) (0.725,0.076332) (0.750,0.100113) (0.775,0.130141) (0.800,0.167772) (0.825,0.214601) (0.850,0.272491) (0.875,0.343609) (0.900,0.430467) (0.925,0.535962) (0.950,0.663420) (0.975,0.816652) (1.000,1.000000)};
\draw[blue!65!black,densely dotted,line width=.9pt] plot coordinates {(0.000,0.000000) (0.025,0.000000) (0.050,0.000000) (0.075,0.000000) (0.100,0.000000) (0.125,0.000002) (0.150,0.000005) (0.175,0.000013) (0.200,0.000031) (0.225,0.000067) (0.250,0.000132) (0.275,0.000243) (0.300,0.000426) (0.325,0.000714) (0.350,0.001151) (0.375,0.001795) (0.400,0.002721) (0.425,0.004023) (0.450,0.005815) (0.475,0.008239) (0.500,0.011468) (0.525,0.015707) (0.550,0.021199) (0.575,0.028234) (0.600,0.037146) (0.625,0.048328) (0.650,0.062230) (0.675,0.079370) (0.700,0.100338) (0.725,0.125808) (0.750,0.156537) (0.775,0.193381) (0.800,0.237299) (0.825,0.289363) (0.850,0.350767) (0.875,0.422835) (0.900,0.507034) (0.925,0.604981) (0.950,0.718458) (0.975,0.849418) (1.000,1.000000)};
\draw[magenta!80!black,line width=.9pt] plot coordinates {(0.000,0.000000) (0.025,0.000000) (0.050,0.000000) (0.075,0.000001) (0.100,0.000006) (0.125,0.000020) (0.150,0.000052) (0.175,0.000117) (0.200,0.000233) (0.225,0.000431) (0.250,0.000744) (0.275,0.001221) (0.300,0.001919) (0.325,0.002909) (0.350,0.004276) (0.375,0.006119) (0.400,0.008557) (0.425,0.011726) (0.450,0.015780) (0.475,0.020899) (0.500,0.027281) (0.525,0.035153) (0.550,0.044765) (0.575,0.056396) (0.600,0.070354) (0.625,0.086977) (0.650,0.106638) (0.675,0.129740) (0.700,0.156725) (0.725,0.188073) (0.750,0.224299) (0.775,0.265962) (0.800,0.313662) (0.825,0.368044) (0.850,0.429799) (0.875,0.499664) (0.900,0.578425) (0.925,0.666921) (0.950,0.766043) (0.975,0.876736) (1.000,1.000000)};
\draw[black,dashed,line width=.9pt] (.12,0.9)--(.20,0.9);
\node[anchor=west] at (.22,0.9) {Classical};
\draw[blue!65!black,densely dotted,line width=.9pt] (.12,0.77)--(.20,0.77);
\node[anchor=west] at (.22,0.77) {Half-liberated};
\draw[magenta!80!black,line width=.9pt] (.12,0.64)--(.20,0.64);
\node[anchor=west] at (.22,0.64) {Free};
\end{tikzpicture}
\caption{Radial attenuation of a degree-eight harmonic with unit boundary
amplitude, for $N=3$. The curves are the exact spectral powers
$\rho^{\alpha_8}$ sampled along the radius.}
\label{attenuation}\end{figure}

For $N>2$ put
\[
 c_N=\sqrt{\frac{N+2}{N-2}},\qquad
 \gamma=\frac{N+\sqrt{N^2-4}}2.
\]
For the free sphere these constants govern two different quantities.
The spherical eigenvalue grows like $c_N k$, whereas the number of
harmonics in degree $k$ grows as a constant times $\gamma^k$. Counting
boundary modes requires both rates.

\begin{prop}\label{boundarycount}
On the free sphere with $N>2$, the eigenvalues satisfy
\[
 \alpha_k=\sqrt{(N-1)c_Nk}-\frac{N-2}{2}+O_N(k^{-1/2}).
\]
The operator $L_{\partial}$ has compact resolvent. If $n_{\partial}(a)$ counts its eigenvalues at most $a$, with
multiplicity, then
\[
 \lim_{a\to\infty}\frac{\log n_{\partial}(a)}{a^2}
   =\frac{\log\gamma}{(N-1)c_N}.
\]
For every $t>0$, the operator $e^{-tL_{\partial}}$ on $L^2(h)$ is
compact but is not Hilbert--Schmidt and is not of trace class.
\end{prop}
\begin{proof}
Corollary~\ref{spectralgrowth} gives $\lambda_k=c_Nk+O_N(1)$.
Substitution into the square-root formula proves the eigenvalue
asymptotic. The dimension of $V_k^\circ$ is
\[
 d_k=\frac{\gamma^{k+1}-\gamma^{-k-1}}{\gamma-\gamma^{-1}},
\]
by Proposition~\ref{harmdim} and its dimension recurrence. Thus
$\log\sum_{j=0}^k d_j=k\log\gamma+O_N(1)$. The increments of
$\lambda_k$ are positive, and so are those of $\alpha_k$. The greatest
degree with $\alpha_k\le a$ is
$k=a^2/((N-1)c_N)+O_N(a)$, by the preceding asymptotic. Substitution
proves the counting formula. Finite multiplicities and
$\alpha_k\to\infty$ prove compactness of the resolvent and of each
positive-time boundary heat operator.

For any $p>0$ the terms in
$\sum_k d_ke^{-pt\alpha_k}$ fail even to tend to zero: their logarithms
are $k\log\gamma-O_N(\sqrt{k})$. In particular the sums of eigenvalues
and of their squares diverge. This gives the last two assertions.
\end{proof}

At a fixed interior radius $\rho=e^{-t}$ the heat average constructs the
Poisson map on $A$ without summing over a basis. A Hilbert--Schmidt norm
on $L^2(h)$ counts the squared multiplier $e^{-2t\alpha_k}$ once for
each of the $d_k$ independent modes. It is this sum that diverges.

\section{Projected heat and universal boundary}\label{ballpde}
Return to the projected integral $\tau_{N,j}$, obtained by retaining
$N$ of the $N+j$ coordinates of a free sphere. Heat is already defined
on the ambient sphere. To obtain a heat equation on the ball we must
check that, if the initial observable depends only on the retained
coordinates, this remains true at every later time. The defect
$d=1-\sum_{i=1}^N x_i^2$ is the simplest observable that records the
contribution of the missing coordinates.

\begin{prop}\label{projectheat}
Put $M=N+j$ with $j\ge1$, and use the intrinsic spherical heat flow
in $M$ coordinates. The polynomials in the first $N$ coordinates form
an invariant subspace. On their norm closures in both $A_u$ and $A$, the restriction is a
Markov semigroup. On the latter it preserves $\tau_{N,j}$. For the
ball defect $d=1-\sum_{i=1}^N x_i^2$ its action is
\[
 T_s d=\frac jM+
 e^{-2Ms/(M-1)}\left(d-\frac jM\right)
\]
for every $s\ge0$.
\end{prop}
\begin{proof}
Write $p_r(e_{i_1}\otimes\cdots\otimes e_{i_r})=x_{i_1}\cdots x_{i_r}$
and extend linearly, using this notation only in this proof.
For an index string $I$ the polynomial $p_r(f_re_I)$ lies in $V_r^\circ$
of the ambient sphere. Indeed, when paired with a word of smaller degree,
every noncrossing pairing in even total degree has an adjacent cap inside
the block of $r$ indices; the projection $f_r$ kills that contraction.
In odd total degree there are no pairings.

By Lemma~\ref{split}, $f_r$ is the identity plus a linear combination of
noncrossing diagrams with fewer than $r$ through strings. This follows
also by expanding its recursion in adjacent contractions and insertions:
any term besides the identity factors through at most $r-2$ tensor
places, and concatenation only removes closed loops at the scalar cost
$M$. In evaluating such a diagram on $e_I$, a cap tests equal input
indices. On the output, an innermost cup sums an adjacent pair of letters
as $\sum_{i=1}^M x_i^2=1$. Erase those cups successively. The letters
left are an ordered subword of $I$. Thus $p_r(f_re_I)$ is the original
word plus a linear combination of shorter words in its visible indices.
Induction on length decomposes every visible word into visible harmonic
components. The spherical heat multiplier scales each of these by a
scalar. Complete positivity, contractivity and stationarity on the
two closures follow by restriction of Proposition~\ref{intrinsicheat}.

Finally $Q_2(x_i)$ is a degree 2 eigenvector. It follows that
$T_s(x_i^2)=M^{-1}+e^{-s\lambda_2}(x_i^2-M^{-1})$.
Sum this formula over the $N$ visible indices and use $\lambda_2=2M/(M-1)$.
\end{proof}
At an equatorial scalar point the missing coordinates are initially
zero. Evaluating $T_s d$ at that point measures how much squared length
they have acquired on average after time $s$.

\begin{cor}
Evaluate projected heat on $A_u$ at an ordinary sphere point $(x,0)$
with $\sum_{i=1}^N x_i^2=1$. Its mean defect is
\[
 E_s(d)=\frac jM\,\left(1-e^{-2Ms/(M-1)}\right)>0
\]
for every $s>0$. Its equilibrium defect is $j/M$.
\end{cor}
\begin{proof}
This character is defined on $A_u$. Evaluate the formula in
Proposition~\ref{projectheat} there, where $d=0$, and
then let $s\to\infty$. In particular the equilibrium values for one
and 2 deletions are $1/(N+1)$ and $2/(N+2)$.
\end{proof}

On the ordinary ball one can see the effect of projection in the
second-order part of the generator. A derivative in a retained
coordinate must first be projected onto the tangent plane of the
ambient sphere.

\begin{prop}
On the first $N$ coordinates of the ordinary sphere in $M=N+j$ real
coordinates, the positive projected Laplacian is
\[
 L_{proj}f=-\frac1{M-1}\,\sum_{i,k=1}^N(\delta_{ik}-x_i x_k)
             \,\partial_i\partial_k f+\sum_{i=1}^N x_i\partial_i f,
\]
with the first spherical eigenvalue normalized to one.
\end{prop}
\begin{proof}
The unscaled positive tangential Laplacian is
$-\sum_{i=1}^M\partial_i^2+(x\cdot\nabla)^2+(M-2)x\cdot\nabla$.
Expand the square on a function of the visible coordinates and divide
by $M-1$. Applying its negative to $1-|x|^2$ also recovers the defect
evolution above.
\end{proof}

Even for $j=2$, when the equilibrium measure is ordinary uniform
volume, the diffusion coefficient in the radial direction depends on
the distance from the center.

There is one calculation in which the projected and radial pictures
agree. Let $\pi:C(B^N_+)\to C(S^{N-1}_+)$ set $d=0$, and write $u_i$
for the boundary coordinates. A quadratic word on the boundary splits
into a constant and a traceless quadratic. These two pieces lift to
the ball separately.

\begin{prop}\label{quadraticlift}
The rule
\[
 H(u_i u_j)=x_i x_j+\frac{\delta_{ij}}N\,d
\]
extends the quadratic boundary relation and agrees with radial Poisson
extension. Its nonconstant part is annihilated by the degree 2
contraction and is a degree 2 eigenvector for projected heat.
\end{prop}
\begin{proof}
On the sphere, split $u_i u_j$ into $u_i u_j-\delta_{ij}/N$ and
its constant part. Lift the first term to
$x_i x_j-(\delta_{ij}/N)\sum_l x_l^2$ and the constant unchanged.
This gives the displayed formula and respects $\sum_i u_i^2=1$.
The contraction sends $x_i x_j$ to $\delta_{ij}$, so it kills the
nonconstant term. That term is also traceless in the ambient sphere,
hence projected heat multiplies it by $e^{-s\lambda_2}$.
The radial formula agrees because $\alpha_2=2$.
\end{proof}

Higher adjacent-traceless tensors likewise lift as polynomials, although
by Section~\ref{radial} their homogeneous lifts can already fail to be
radially harmonic in degree three. There is a more basic question about
the universal ball. Can we extend even the coordinate functions by a
single unital completely positive map defined on the whole boundary
algebra?

On the operator row ball the free holomorphic calculus \cite{PopHol}
and the pluriharmonic Dirichlet theorem \cite[Theorem 4.1]{Pop} use
a Poisson transform on full Fock space. Our boundary data instead lie
in the self-adjoint sphere algebra, with restriction given by $\pi$.
The relevant finite matrix sets over the Euclidean ball are studied in
\cite{EP}. In two variables our set is the wild disk of
\cite[Section 7.2]{EHKM}, where the following notion of boundary
applies.
\begin{defn}
A finite-dimensional point of a matrix convex set belongs to its
Arveson boundary if every dilation within the set splits off the
original family as a reducing summand.
\end{defn}
A coordinate-preserving extension would dilate every disk point to a
sphere point by Stinespring's theorem. It therefore suffices to find
an Arveson boundary point of the disk with nonzero defect.

\begin{prop}\label{diskobst}
For the universal self-adjoint disk there is no unital completely positive
map $H:C(S^1_+)\to C(B^2_+)$ sending its 2 coordinates $u_i$ to $x_i$.
\end{prop}
\begin{proof}
We make the boundary phenomenon in \cite[Section 7.2]{EHKM} explicit
with a $3\times3$ witness, then use it to obstruct the coordinate-preserving
unital completely positive map.
With $p=1/2$ and $q_0=\sqrt{1-p^2}$ take the pair $A=(A_1,A_2)$ given by
\[
 A_1=\begin{pmatrix}0&0&p\\0&q_0&0\\p&0&0\end{pmatrix},
 \qquad A_2=\begin{pmatrix}q_0&0&0\\0&0&p\\0&p&0\end{pmatrix}
\]
Their defect is $diag(0,0,1-2p^2)$. Suppose this pair is the
compression of a disk representation $Y_i=\left(\begin{smallmatrix}A_i&B_i\\
B_i^*&C_i\end{smallmatrix}\right)$. Positivity of the top-left corner of
the larger defect gives $\sum B_iB_i^*\le I-\sum A_i^2$. Hence both
$B_i$ have range in $\mathbb C e_3$. That same corner kills $e_1,e_2$; positivity
of the full defect forces its off-diagonal corner also to have zero first
and second rows. This corner is $-\sum(A_iB_i+B_iC_i)$. Since
$A_1 e_3=p e_1$ and $A_2 e_3=p e_2$, its first 2 rows force
$B_1=B_2=0$. Thus every disk dilation splits off the original pair.

If $H$ existed, compose it with evaluation at $A$ and apply Stinespring's
theorem. The resulting dilation is a representation of $C(S^1_+)$, so
its coordinates satisfy $\sum Y_i^2=I$. On the reducing 3-dimensional
subspace this would give $\sum A_i^2=I$, contrary to the computed defect.
\end{proof}
For the pair in the proof, the defect is a multiple of the projection
onto the third coordinate axis, and $A_1$ moves that axis. The squared
radius is therefore noncentral. This explains precisely where the
example drops out on passing to the radial completion of
Theorem~\ref{poissonmap}.

One can also distinguish the two boundaries by the dimensions of
their irreducible representations. For the sphere quotient these can
be read from the free-circle classification in \cite[Section 4]{FB}.

\begin{prop}\label{circlerepresentations}
Every irreducible representation of $C(S^1_+)$ has dimension at most
two. With $z=u_1+iu_2$, its central parameter $z^2=a$ gives one
unitary-equivalence class of 2-dimensional irreducible representations
for $|a|<1$ and two characters for $|a|=1$.
The disk point in Proposition~\ref{diskobst} is instead an irreducible
3-dimensional Arveson boundary point.
\end{prop}
\begin{proof}
The sphere relation gives
\[
 z^*z+zz^*=2,\qquad z^2z^*=z^*z^2.
\]
Thus $z^2$ is central. After setting $z^2=a$, every word reduces to
the span of $1,z,z^*,zz^*$, so an irreducible image is a matrix
algebra of dimension at most four. Its representation dimension is at
most two. The parameter classification is \cite[Proposition 4.1]{FB}.

For the disk matrices of Proposition~\ref{diskobst},
\[
 I-A_1^2-A_2^2=\frac12\,e_{33},\qquad
 A_1e_{33}=\frac12\,e_{13},\qquad A_2e_{33}=\frac12\,e_{23}.
\]
These elements and their adjoints generate every matrix unit, proving
irreducibility. The dilation computation in that proposition proves the
Arveson boundary assertion.
\end{proof}

Writing the free circle in terms of $z=u_1+iu_2$ places it at one end
of a family of quantum conics \cite{FB}. The scalar points form the
same circle throughout the family. The irreducible operator
representations change at the endpoint.

\begin{defn}
For $-1\le t<1$, the quantum disc is the universal $C^*$-algebra
generated by $z=x+iy$ with $x,y$ self-adjoint and
\[
 z^*z-tzz^*=1-t.
\]
The parameter $t$ is fixed for each algebra.
\end{defn}
At $t=-1$ the defining equation is $z^*z+zz^*=2$, the free-circle
relation just used. As soon as $-1<t<1$, an infinite-dimensional
weighted shift appears.

\begin{prop}
For $-1<t<1$, the quantum-disc algebra is the Toeplitz algebra.
Its irreducible representations are the circle characters and the
Fock representation
\[
 ze_m=\sqrt{1-t^{m+1}}\,e_{m+1},\qquad m\ge0,
\]
up to unitary equivalence. At every parameter $-1\le t<1$, its
classical points form the unit circle.
\end{prop}
\begin{proof}
The classification and faithfulness of the Fock model for $-1<t<1$
are given in \cite{FB}. The weights tend to one, so its image is
contained in the Toeplitz algebra. Conversely, spectral calculus on
$1-zz^*$ gives the rank-one projection onto $e_0$; multiplying by the
shift and its adjoint gives all matrix units. The difference between
$z$ and the unilateral shift is compact, so the image contains that
shift and is the Toeplitz algebra. The scalar relation reduces to
$(1-t)|z|^2=1-t$, giving the circle.
\end{proof}

For the universal self-adjoint disk the relation is the inequality
$z^*z+zz^*\le2$. Its characters fill the closed disk, while those of
the quantum discs above lie on its circumference.

The sphere and ball relations share another property that matters when
one tries to extend these constructions to other free varieties. Each
bounds the norm of every coordinate in every representation. For the
sphere this follows from $1-\sum x_i^2=0$ modulo the defining ideal,
and for the ball it follows from the defining inequality. The elliptic
quadrics in \cite[Sections 1 and 5]{FB} show how these boundedness
properties can come apart. Compactness at each matrix size need not
give a uniform norm bound, and a uniform bound on bounded
representations need not admit an algebraic sum-of-squares certificate.
For a differential equation on such a variety one must specify the
operator domain as well as the integration state.

\section{Stereographic projection}\label{stereo}
The balls of Section~\ref{ball} describe bounded pieces of affine
space by an inequality on the coordinates. Stereographic projection
suggests another way to obtain a free plane, starting with a sphere
and deleting its north pole. To see which features of the ordinary
plane such a chart should recover, recall its descriptions in Cartesian
and polar coordinates.

\begin{prop}
Ordinary Euclidean space has the function-algebra descriptions
\[
 C_0(\mathbb R^N)=\bigotimes_{i=1}^N C_0(\mathbb R),\qquad
 C_0(\mathbb R^N)=
 \{F\in C_0([0,\infty),C(S^{N-1}))\mid F(0)\in\mathbb C1\}.
\]
It is also the quotient of the tautological line bundle over
$\mathbb RP^{N-1}$ obtained by collapsing its zero section.
\end{prop}
\begin{proof}
The first formula is the function algebra of a Cartesian product.
For the second, write $v=ru$: the radius and direction determine every
nonzero vector, and all directions collapse at zero. The condition on
$F(0)$ is exactly continuity at that point. For the last description,
a pair $(l,v)$ with $v\in l$ is determined by $v$ away from zero.
The map $(l,v)\to v$ is proper and identifies precisely the zero
section, so the induced bijection from its quotient is a homeomorphism.
\end{proof}

The Cartesian description uses commuting factors, and the polar
description uses a central radius. There is also a description in
terms of a single character. A function on the punctured sphere
vanishes at infinity precisely when it extends over the missing pole
with value zero. The kernel of evaluation at the pole makes sense on
the universal free sphere as well.

\begin{lem}\label{puncturedideal}
In the universal algebra $C(S^N_+)$, let $\epsilon_p$ be the north-pole character
$p=(1,0,\ldots,0)$. Then
\[
 I_p=\ker\epsilon_p=\overline{C(S^N_+)(1-t)C(S^N_+)},
\]
where the bar denotes closed linear span.
\end{lem}
\begin{proof}
The ideal on the right is killed by $\epsilon_p$. In its quotient
$t=1$, so $\sum_i x_i^2=0$. Positivity forces each $x_i=0$, and
the quotient is exactly $\mathbb C$. Hence the ideal is the kernel of that
character.
\end{proof}

Classically $I_p=C_0(S^N-\{p\})$. Stereographic projection
identifies it with $C_0(\mathbb R^N)$ and thus transports Euclidean
addition to the punctured sphere. It is worth keeping track of where
the addition coproduct takes its values, since the sum of two large
opposite vectors can remain bounded.

\begin{prop}\label{classicalchart}
With $r^2=\sum_i v_i^2$, the maps
\[
 \Phi(v)=\left(\frac{r^2-1}{1+r^2},\frac{2v}{1+r^2}\right),
 \qquad \Psi(t,x)=\frac{x}{1-t}
\]
are inverse homeomorphisms between $\mathbb R^N$ and the sphere with
its north pole removed. Transported addition gives
$\Delta_{add}f(P,Q)=f(\Phi(\Psi(P)+\Psi(Q)))$, with values in the
multiplier algebra of $I_p\otimes I_p$.
\end{prop}
\begin{proof}
Substitution gives the sphere equation and $1-t=2/(1+r^2)$;
substituting this in $\Psi$ proves both inverse identities. For
$x=\sqrt{1-t^2}\,u$ the chart is
$v=\sqrt{(1+t)/(1-t)}\,u$, so it preserves direction. Euclidean
addition is associative, hence its transport defines the coproduct.
For $f\in C_0(\mathbb R^N)$, the function $f(v+w)$ is bounded and
continuous, so it belongs to
$M(C_0(\mathbb R^N)\otimes C_0(\mathbb R^N))=C_b(\mathbb R^{2N})$.
It need not vanish at infinity: along $(v,-v)$ it equals $f(0)$.
\end{proof}

For operator coordinates the expression $x_i/(1-t)$ must be given an
order before we can ask about addition or integration. Write $b=1-t$
and suppose that $b$ is invertible in a unital $C^*$-algebra. Dividing
on the right will let us recover the height from the positive element
$\sum_i z_i^*z_i$, even when the chart coordinates $z_i$ themselves
are not self-adjoint.

\begin{thm}\label{rightchart}
The map $z_i=x_i b^{-1}$ is a bijection from sphere representations with $b$
invertible onto families satisfying
\[
 (1+R)z_i=z_i^*(1+R),\qquad R=\sum_i z_i^*z_i .
\]
Its inverse is
\[
 t=(R-1)(R+1)^{-1},\qquad x_i=2z_i(R+1)^{-1}
\]
with $b=1-t=2(1+R)^{-1}$.
\end{thm}
\begin{proof}
In the forward direction,
\[
 R=b^{-1}(1-t^2)b^{-1}=(1+t)(1-t)^{-1},
 \qquad b=2(1+R)^{-1}.
\]
Writing $x_i=z_i b$, self-adjointness is precisely $z_i b=b z_i^*$,
which becomes the displayed condition after multiplication by $b^{-1}$
on both sides. Conversely put $b=2(1+R)^{-1}$ and use that condition
to make each $x_i$ self-adjoint. Then
$\sum_i x_i^2=\sum_i x_i^*x_i=bRb=2b-b^2$ and $t=1-b$ completes
the family. The two substitutions are inverse.
\end{proof}

For scalars the chart relation simply says that each $z_i$ is real.
On the reduced free sphere the support of the latitude stays away
from both poles. This makes the chart bounded and also allows us to
divide its coordinate column by its radius.

\begin{cor}\label{chartpolar}
On the reduced $S^N_+$ with $N\ge2$, both $1-t$ and $1+t$ are
invertible. The right chart has squared radius $R=(1+t)/(1-t)$ and
polar column
\[
 u_i=z_iR^{-1/2}=x_i(1-t^2)^{-1/2},\qquad \sum_i u_i^*u_i=1.
\]
The law of $R$ is the image of the latitude law under
$t\to(1+t)/(1-t)$.
\end{cor}
\begin{proof}
Proposition~\ref{coordlaw} in $N+1$ coordinates gives
$\|t\|=2/\sqrt{N+3}<1$. The inverse functions are therefore bounded.
Theorem~\ref{rightchart} gives $R$; its factors commute because they
are functions of $t$. This proves the polar formula, and
$\sum_i x_i^2=1-t^2$ gives the isometry identity. Functional calculus
gives the law assertion.
\end{proof}

The joint law of this direction column and the latitude is considered
in Section~\ref{moments}. There is a second natural order of division
in the chart itself. Placing $b^{-1/2}$ on each side of $x_i$ gives a
self-adjoint coordinate, but recovering the height now requires solving
an equation for $b$.

\begin{prop}\label{symmetricchart}
A self-adjoint family $y_i$ is of the form
$y_i=b^{-1/2}x_i b^{-1/2}$ for sphere coordinates with $b=1-t$
invertible exactly when there is a positive invertible solution of
\[
 b+\sum_i y_i b y_i=2.
\]
Each such solution gives $x_i=b^{1/2}y_i b^{1/2}$ and $t=1-b$.
The solution $b$ need not be unique, already for the free circle.
\end{prop}
\begin{proof}
Conjugating $\sum_i x_i^2=2b-b^2$ by $b^{-1/2}$ gives the equation.
Conversely the equation implies $b\le2$ and
$\sum_i x_i^2=2b-b^2$, proving the sphere relation. For nonuniqueness,
put
\[
 y=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 b_s=\begin{pmatrix}1&s\\s&1\end{pmatrix},\qquad -1<s<1.
\]
Every $b_s$ is positive and invertible, and $yb_sy=b_{-s}$, so it
solves the equation. The heights $1-b_s$ are distinct, but the symmetric
chart coordinate is always $y$.
\end{proof}

We turn to the volume carried by the ordinary chart. Starting with
round probability gives a probability density on the plane. Starting
with Lebesgue measure gives an infinite measure on the punctured
sphere. Both follow from the same length factor in the derivative of
$\Phi$. Write $dA$ for ordinary area on $S^N$ and $A_N$ for its total
area.

\begin{prop}\label{volume}
For measurable $f\ge0$ on the punctured sphere,
\[
 \int_{\mathbb R^N} f(\Phi(v))\,dv
   =\int_{S^N-\{p\}} f(t,x)(1-t)^{-N}\,dA(t,x).
\]
In the other direction the image of $dA/A_N$ on the plane has density
$A_N^{-1}(2/(1+|v|^2))^N$ with respect to Lebesgue measure.
\end{prop}
\begin{proof}
Put $b=2/(1+|v|^2)$, so $\Phi(v)=(1-b,bv)$.
For a vector $w$ based at $v$ put $c=db(w)=-b^2\langle w,v\rangle$.
The squared length of $d\Phi(w)$ is
\[
 b^2|w|^2+2bc\langle w,v\rangle+(1+|v|^2)c^2=b^2|w|^2 .
\]
Thus every tangent length is multiplied by $b$ and volume by $b^N$.
Since $b=1-t$, both changes of variables follow. The pole has zero
round area and the transported volume has infinite mass.
\end{proof}
The probability density on the plane is radial. It can also be obtained
by dividing a Gaussian vector by the length of an independent one.

\begin{cor}
Let $G,H$ be independent standard real Gaussian vectors in
$\mathbb R^N$. The law of $G/|H|$ is the image of round probability
under stereographic projection. For $N=2$ its density is
$1/(\pi(1+|v|^2)^2)$.
\end{cor}
\begin{proof}
Conditioning on $|H|=s$, the density of $G/s$ contributes the factor
$s^N e^{-s^2|v|^2/2}$. The radial Gaussian density of $|H|$ is
proportional to $s^{N-1}e^{-s^2/2}$. Integrating their product gives
\[
 \int_0^\infty s^{2N-1}e^{-(1+|v|^2)s^2/2}\,ds
 =\frac{2^{N-1}\Gamma(N)}{(1+|v|^2)^N}.
\]
The resulting probability density is proportional to
$(1+|v|^2)^{-N}$, hence agrees with Proposition~\ref{volume} by
normalization. For $N=2$, the area $A_2=4\pi$ gives the stated density.
\end{proof}

On the reduced free sphere we likewise know the law of the squared
chart radius, since $R=(1+t)/(1-t)$. Integrating a general polynomial
in the chart coordinates requires the joint law of radius and
direction. This is a question about the spherical trace, even before
one asks for an invariant infinite-volume integral on a free plane.

\section{Moments and spherical coordinates}\label{moments}
The product formula of Section~\ref{law} describes the law of one
coordinate on the free sphere. To get its moments we now compute the
Fourier coefficients of the circular weight. The calculation recovers
the finite formulas in \cite{BCZ} and gives a point of comparison for
the mixed moments that arise when several coordinates form a block.

For $N>2$ recall that $W=\sqrt{N+2}\,x_N$, where $q+q^{-1}=-N$
and $-1<q<0$. By Theorem~\ref{rog} its law is the image under
$z\to z+z^{-1}$ of normalized circle measure weighted by
$K(z)/\int_{\mathbb T}K$, with
\[
 K(z)=\left|\frac{(z^2;q)_\infty}{(-qz^2;q)_\infty}\right|^2
\]
Since $K(-z)=K(z)$, only even Fourier indices occur. Put $v=z^2$ and
write the normalized density as $F(v)=\sum_{j\in\mathbb Z}F_jv^j$.
We can leave the integral of $K$ unevaluated, since the normalization
is fixed by $F_0=1$. Introduce the products
\[
 \Theta(v)=(v;q)_\infty(q/v;q)_\infty,\qquad
 Z(v)=\frac{\Theta(v)}{\Theta(-v)}.
\]
Shifting $v$ by a factor of $q$ gives a simple relation for $Z$.

\begin{lem}\label{thetashifts}
The products above satisfy
\[
 \Theta(qv)=-v^{-1}\Theta(v),\qquad Z(qv)=-Z(v),\qquad
 K(z)=(v-v^{-1})Z(v),
\]
where $v=z^2$. The last product has a removable singularity at $v=-1$.
\end{lem}
\begin{proof}
Move the first factor outside each infinite product to obtain the
identity for $\Theta$. Taking the quotient at $v$ and $-v$ gives
the identity for $Z$. Finally use
$(v^{-1};q)_\infty=(1-v^{-1})(q/v;q)_\infty$ and
$(-v;q)_\infty=(1+v)(-qv;q)_\infty$ to recover $K$.
The factor $v-v^{-1}$ cancels the simple pole of $Z$ at $-1$.
\end{proof}

The identity $Z(qv)=-Z(v)$ lets us compare Laurent coefficients on two
circles whose radii differ by a factor of $|q|$. Only one pole lies
between them, and the same residue enters every coefficient.

\begin{thm}\label{fourier}
For every integer $j$ the circular coefficient of index $2j$ for $W$ is
\[
 F_j=(-1)^j\frac{q^{j-1}(1+q)^2}{(1+q^{j-1})(1+q^{j+1})}.
\]
In particular the odd moments vanish and the even moments are
\[
 h(W^{2k})=\sum_{j=-k}^k \binom{2k}{k+j}F_j
\]
for $k\ge0$.
\end{thm}
\begin{proof}
On $|q|<|v|<1$, let $b_j$ be the Laurent coefficients of $Z$.
Fix $|q|<R<1$. Integrate $Z(v)v^{-j-1}\,dv/(2\pi i)$ first at
radius $R$, then at radius $R/|q|$. The first integral is $b_j$.
In the second put $y=qv$. Rotation through $\pi$ preserves orientation
and $Z(y/q)=-Z(y)$, so the second integral is $-q^j b_j$.
The poles of $Z$ are simple and located at $-q^m$, $m\in\mathbb Z$.
Only $-1$ lies between the two circles. If $b$ is the residue of $Z$ there,
the difference of the integrals gives
\[
 -(1+q^j)b_j=b(-1)^{-j-1},\qquad
 b_j=b\frac{(-1)^j}{1+q^j}.
\]
Since the product $(v-v^{-1})Z(v)$ is regular across the unit circle,
its Laurent coefficients there are $b_{j-1}-b_{j+1}$. This difference is
\[
 b(1-q^2)\frac{(-1)^j q^{j-1}}
 {(1+q^{j-1})(1+q^{j+1})}.
\]
Divide by its value at $j=0$. This proves the density formula of
\cite[Theorem 5.1]{BCZ}. Finally, integrating
$(z+z^{-1})^{2k}$ against $F(z^2)$ selects the constant term. It gives
the asserted sum since $F_{-j}=F_j$. The odd powers have no constant term.
\end{proof}

The coefficient $F_j$ occurs in the proof as a difference of two
neighboring Laurent coefficients. Moving that difference onto the
binomial factors gives the finite sum of \cite[Theorem 5.2]{BCZ}.

\begin{cor}\label{bczsum}
For $k\ge0$, the even moment is
\[
 h(W^{2k})=\frac{1+q}{q-1}\cdot\frac1{k+1}
 \sum_{j=-k-1}^{k+1}(-1)^j\binom{2k+2}{k+1+j}\frac{j}{1+q^j},
\]
with the same parameter $-1<q<0$.
\end{cor}
\begin{proof}
Put $g_j=(-1)^j/(1+q^j)$. The proof of Theorem~\ref{fourier} gives
$F_j=(g_{j-1}-g_{j+1})/(g_{-1}-g_1)$, with
$g_{-1}-g_1=(1-q)/(1+q)$. Shift the two binomial sums by one index,
extending binomial coefficients by zero outside their range. The
coefficient of $g_j$ becomes
\[
 \binom{2k}{k+j+1}-\binom{2k}{k+j-1}
 =-\frac{j}{k+1}\binom{2k+2}{k+1+j}.
\]
This identity follows from factorials, including at the extreme indices.
Substitution gives the stated sum.
\end{proof}

For $N=2$ we obtained the density $|x|$ from the half-liberated circle
model. The same density can now be recovered coefficient by coefficient
as $q\to-1$.

\begin{prop}
As $q\to-1$ from above, $F_j\to0$ for odd $j$ and
$F_j\to1/(1-j^2)$ for even $j$. The limiting coordinate law is
$|x|\,dx$ on $[-1,1]$, so its square is uniform on $[0,1]$.
\end{prop}
\begin{proof}
Allow $N=t+t^{-1}$ to be real in the scalar recurrences, with
$0<t<1$. Their product measures extend continuously in each fixed
moment to $t=1$: only finitely many recurrence steps are involved,
and the coefficients $k_r$ remain positive. At the endpoint the
recurrence is the one proved for the free circle.

For odd $j$, the numerator $(1+q)^2$ in $F_j$ tends to zero while
the two denominator factors stay away from zero. For even $j$, use
$(1+q^m)/(1+q)\to m$ for odd integers $m$, including negative $m$.
This gives $1/(1-j^2)$. These are exactly the Fourier coefficients of
$(\pi/2)|\sin(2\theta)|$ in $v=e^{2i\theta}$. Indeed, integration
of $\sin\phi\cos(j\phi)$ on $(0,\pi)$ gives $2/(1-j^2)$ for
even $j$, while the second half-period cancels odd indices.
Since $x=\cos\theta$ at $N=2$, the image density is $|x|$.
\end{proof}

One latitude suffices for all the calculations above. In spherical
coordinates one also groups several coordinates together, first taking
the length of a block and then dividing by that length to obtain a
direction. The squared length makes sense for every block on the free
sphere.

\begin{defn}
For $1\le k<N$, the squared radius of the first block is
\[
 E_k=r_k^2=\sum_{i=1}^k x_i^2.
\]
The complementary block has squared radius $1-E_k$.
\end{defn}
The identity $\sum_i x_i^2=1$ expresses the complementary squared
radius in terms of the first. It also determines the covariance of two
distinct coordinate squares once the variance of one square is known.

\begin{prop}\label{energy}
On the free sphere $E_{N-k}$ has the same law as $1-E_k$. Moreover
\[
 h(E_k)=\frac{k}{N},\qquad
 Var(E_k)=\frac{k(N-k)}{N^2(N+1)}
\]
with both moments taken in the invariant state.
\end{prop}
\begin{proof}
The complement identity and permutation symmetry give the law assertion.
Put $Y_i=x_i^2$. By permutation symmetry the variances have a common
value $v$, and the covariances for ordered distinct indices have a
common value $c$. Taking the covariance of $Y_1$ with $\sum Y_i=1$
gives $v+(N-1)c=0$. The degree 4 calculation in Section~\ref{three}
gives
\[
 v=\frac{2}{N(N+1)}-\frac1{N^2}
   =\frac{N-1}{N^2(N+1)}
\]
The sum of $k$ variances and $k(k-1)$ covariances gives the result.
\end{proof}

For the ordinary and half-liberated spheres one can identify the whole
block law by normalizing Gaussian vectors. This gives a way to compare
their variances with the free value just obtained.

\begin{prop}
The law of $E_k$ on the ordinary sphere is beta with parameters
$k/2,(N-k)/2$. On the half-liberated sphere it is beta with parameters
$k,N-k$. At $N=4$, $k=2$, their variances are respectively $1/12$
and $1/20$, the latter also being the free variance.
\end{prop}
\begin{proof}
Normalizing independent real Gaussians gives the first beta law.
In the complex-sphere matrix model,
$E_k=(\sum_{i=1}^k|w_i|^2)I$; normalized complex Gaussians give
the second. Substitute the parameters in the beta variance formula and
use Proposition~\ref{energy} for the free variance.
\end{proof}

Consider the block of two coordinates at $N=4$. Its free variance
agrees with the half-liberated variance, but its higher moments involve
a sum over words $x_{i_1}^2\cdots x_{i_m}^2$ with $i_j\in\{1,2\}$.
For a single latitude all tensor indices were equal. Here the pairing
conditions depend on the sequence of indices being summed. This block
is also the squared radius of the projected disk of Section~\ref{ball}.
In particular, its first two moments leave open whether its support
contains zero.

For the block complementary to a single latitude $t$, the squared
radius is just $1-t^2$. Its square root is invertible in the reduced
algebra when $N>2$, so in this case we can carry out the second step
and define the direction.

\begin{prop}\label{latitudedirection}
On the reduced free sphere with $N>2$, put $t=x_N$ and
$r=(1-t^2)^{1/2}$. Then $r$ is invertible, and
\[
 u_i=x_i r^{-1},\qquad \sum_{i<N}u_i^*u_i=1,\qquad
 x_i=u_i r,\qquad u_i r=r u_i^*,
\]
for each visible coordinate $i<N$.
\end{prop}
\begin{proof}
Proposition~\ref{coordlaw} gives $\|t\|<1$, hence invertibility
of $r$. Since $\sum_{i<N}x_i^2=r^2$, conjugation by $r^{-1}$ gives
the isometry identity. The last two identities follow from the
definition of $u_i$ and self-adjointness of $x_i$.
\end{proof}

The latitude law fixes the distribution of $r$. To integrate words in
the original coordinates, however, we must know how $r$ occurs between
the factors $u_i$ and $u_i^*$. Already on $S^2_+$ this asks for mixed
moments of $t$ and $(u_1,u_2)$. The noncrossing moment--cumulant
relations of \cite{Speicher} give a test for any proposed freeness
relation.

On the free circle this calculation can be carried through. There
$r=|x_1|$, and the direction on its support is the sign of $x_1$.
Proposition~\ref{circlesigns} gives the joint law explicitly. A single central uniform
variable determines both absolute values, and the two signs are freely
independent.

\section{The music of the spheres}\label{music}
We return to the wave equation of Section~\ref{pde}. On $V_r^\circ$
it reads $f''+\lambda_r f=0$, so one hears a single frequency from
every mode in this space. There are two pieces of spectral information
here, the pitch and the number of independent modes that can produce
it. The same distinction enters the spectral action \cite{Action},
where a trace counts each Dirac eigenvalue with its multiplicity.
\begin{defn}
With the first positive pitch tuned to $1$, the degree-$r$ pitch is
$\omega_r=\sqrt{\lambda_r}$ and its multiplicity is $\dim V_r^\circ$.
\end{defn}
Tuning the first pitches alike leaves the higher pitches available for
comparison. One can also distinguish two spheres when they have
different numbers of harmonics at a pitch they share.

\begin{thm}\label{firstnotes}
For $N\ge3$ the first degrees distinguishing each pair are as follows:
\[
\begin{array}{l|cc}
 &\text{by pitch}&\text{by multiplicity}\\[2pt]\hline
 S^{N-1},\ S^{N-1}_* &3&2\\
 S^{N-1},\ S^{N-1}_+ &3&2\\
 S^{N-1}_*,\ S^{N-1}_+&4&3
\end{array}
\]
From degree 4 onwards the classical pitch is strictly highest and the
free pitch strictly lowest.
\end{thm}
\begin{proof}
For the pitch comparison use Proposition~\ref{increment}. The function
$m\to\tanh((2m+1)u)/\tanh u$ is strictly concave on $[0,\infty)$.
Its values at $0$ and $1$ are $1$ and $(N+1)/(N-1)$. The straight line
through them is $1+2m/(N-1)$. Thus the free increments agree with the
half-liberated ones through $r=2$ and are strictly smaller for $r\ge3$.
The half-liberated increments agree with the ordinary ones through $r=1$
and are strictly smaller for $r\ge2$. Summing the increments gives
$\lambda_r$, so taking square roots proves the first column of the table.
The first squared-pitch gaps are
\[
 \lambda^{cl}_3-\lambda^*_3=\frac{2}{N-1},\qquad
 \lambda^*_4-\lambda^+_4=\frac{2(N-2)(N+1)}{(N-1)(N^2-N-1)}
\]
where the second difference also follows by using
$g^+_3=(N^2+N-1)/(N^2-N-1)$.

All 3 multiplicities start with $1,N$. At degree 2, removing the
trace gives $N(N+1)/2-1$ symmetric quadratics on the ordinary sphere
and $N^2-1$ quadratics on each quantum sphere. At degree 3 the free
multiplicity is $d_3=N^3-2N$ by the splitting in Section~\ref{three} and the
first-row harmonic decomposition in \cite[Section 7.4]{DFW}.
For the half-liberated count, use its complex sphere model from the same
reference. The upper matrix entry of $x_ix_jx_k$ is
$z_i\bar z_jz_k$, and the lower entry is determined by conjugating
the variables. The two holomorphic positions are symmetric. The
bidegree $(2,1)$ monomials are independent on the complex unit sphere
by homogeneity, giving $N\binom{N+1}{2}$ words after symmetrization.
The lower-degree part consists of the $N$ linear modes, embedded by
multiplying by $\sum_j|z_j|^2$. Subtracting these leaves
$N\binom{N+1}{2}-N$ harmonics. The free multiplicity exceeds this
by $N(N-2)(N+1)/2$.
\end{proof}

For the two-spheres of Figure~\ref{portrait}, the comparison is
particularly easy to read from the squared pitches.

\begin{cor}
For $N=3$, the squared pitches are
\[
\begin{array}{l|cccc}
 \text{degree}&1&2&3&4\\[2pt]\hline
 S^2&1&3&6&10\\
 S^2_*&1&3&5&8\\
 S^2_+&1&3&5&36/5
\end{array}
\]
in the common tuning $\omega_1=1$. At $N=2$ the classical circle
separates from the other two in degree 3 by pitch and degree 2
by multiplicity; the half-liberated and free circles coincide.
\end{cor}
\begin{proof}
Insert $N=3$ in Proposition~\ref{increment} and sum the increments.
For example the free increments are $1,2,2,11/5$. At $N=2$ the
classical and half-liberated eigenvalue formulas first differ in degree
three. Their degree 2 multiplicities are $2$ and $3$, respectively.
The equality of the two quantum circles is Lemma~\ref{circlelaw}.
\end{proof}

At $N=1$ all three algebras describe the two-point sphere. For a
musical comparison beyond these three families we turn to the quantum
sphere played by Connes.

At the Coll\`ege de France on 13 October 2011, Alain Connes played
\emph{Au clair de la lune} on a quantum sphere \cite{Concert}. He began
on mode 25. Then he asked the audience for another starting number greater
than ten. Someone called out 13, and he began the tune again:
\[
 13,\ 13,\ 13,\ 15,\ 17,\ 15,\ 13,\ 17,\ 15,\ 15,\ 13
\]
In the transcript Connes credits Podle\'s, Brain and Landi, and refers
to a well-chosen deformation parameter. The spin geometry of \cite{BL}
contains an angular Dirac operator with quantum-integer spectrum as in
\cite{DS}. The full Dirac operator also has another spectral term
\cite[Corollary 5.5]{BL}, and the transcript leaves the calibration
unspecified. For an explicit comparison we take the angular scale
\[
 [n]_p=\frac{p^n-p^{-n}}{p-p^{-1}},\qquad p=2^{1/12},\qquad n\ge1.
\]
The choice $p=2^{1/12}$ lets us interpret a shift of one degree at high
pitch as a semitone. Thus the two-degree steps $13\to15\to17$ in the
melody suggest looking at ratios of notes a fixed number of degrees
apart.

\begin{lem}\label{quantumintervals}
Replacing $p$ by $p^{-1}$ leaves $[n]_p$ unchanged. For an integer $j>0$,
\[
 R_{n,j}=\frac{[n+j]_p}{[n]_p}
 =p^j\frac{1-p^{-2(n+j)}}{1-p^{-2n}}\to p^j
\]
as $n\to\infty$. Thus a fixed shift of $j$ degrees approaches an
interval of $j$ equal-tempered semitones.
\end{lem}
\begin{proof}
Inversion of $p$ changes the signs of both numerator and denominator
in $[n]_p$. Dividing the two quantum integers and factoring out their
positive powers of $p$ gives the displayed ratio. Its correction factor
tends to one, and $p^j=2^{j/12}$ is the stated musical interval.
\end{proof}

A fixed pattern of degree shifts therefore approaches the corresponding
equal-tempered melody as its starting degree rises. A chord poses a
different tuning question. In a pure major triad the three frequencies
are in the ratios $4:5:6$, so the third and the fifth must approximate
$5/4$ and $3/2$ above the same root.

\begin{defn}
The signed tuning error of a frequency ratio $x$ against a target $y$
is $1200\log_2(x/y)$ cents. The error of a major triad is the larger
absolute error of its third and fifth against $5/4$ and $3/2$.
\end{defn}
An octave contains $1200$ cents, and an equal-tempered semitone contains
$100$. For the much smaller discrepancies that occur below, it is
helpful to convert a cent error back to a relative frequency error.

\begin{lem}
An error of $c$ cents corresponds to relative frequency error
\[
 \frac{x}{y}-1=2^{c/1200}-1
 =\frac{\log2}{1200}\,c+O(c^2)
\]
as $c\to0$.
\end{lem}
\begin{proof}
Exponentiate $c=1200\log_2(x/y)$ and expand the exponential at zero.
\end{proof}

One cent is about $0.058\%$ in frequency, and $3.837$ cents is roughly
$0.22\%$. A negative signed error means the interval is flat, a
positive error that it is sharp. The following comparison uses the
larger of the two absolute errors in each chord.

\begin{prop}\label{triad}
On $S^2_+$ the modes $8,12,17$ give a major triad with error below
$3.837$ cents. On the quantum-integer scale $[n]_{2^{1/12}}$, the infimum of
the error over all triples of distinct positive modes is
\[
 1200\log_2\left(\frac{2^{1/3}}{5/4}\right)
 =13.68628\ldots\ \text{cents}
\]
and is approached as the root tends to infinity.
\end{prop}
\begin{proof}
For $N=3$ compute $d_0,d_1,\ldots=1,3,8,21,55,\ldots$ and
$a_r=d_r-a_{r-1}$, starting from $a_{-1}=0$.
Summing $(d_0+\cdots+d_r)/a_r$ for $0\le r<k$ gives the following
values of $\lambda_k$ for $k=8,12,17$, respectively:
\[
 \frac{17787}{1105},\qquad \frac{573778224}{22914385},\qquad
 \frac{80853025082059}{2232250643545}
\]
Taking square roots of the ratios $\lambda_k/\lambda_8$ gives
$1:1.24723335\ldots:1.50005245\ldots$.
The signed errors are $-3.83602$ and $+0.06054$ cents to five decimal
places. On a piano the corresponding errors are $+13.68629$ and
$-1.95500$ cents.

For the quantum integers put $b=p^4/(5/4)$. To attain an error at most
$1200\log_2b$, the third and fifth would both have to belong to
\[
 I_3=[(5/4)/b,(5/4)b],\qquad I_5=[(3/2)/b,(3/2)b],
\]
respectively. Write the 3 degrees as $n,n+d,n+e$, with $0<d<e$.
The formula for $R_{n,d}$ makes it strictly decreasing in $n$ and
strictly increasing in $d$, with $R_{n,d}>p^d$. Since the upper end
of $I_3$ is $p^4$, only $d=1,2,3$ are possible. For these three $d$,
the values of $n$ with $R_{n,d}\in I_3$ are, respectively, $4$, $9$,
and $16,17$. To reproduce this short check, substitute each listed
$n$ and its two neighbors in $R_{n,d}$ and use monotonicity.
The table gives the two consecutive ratios straddling the target fifth
for each of these roots.
\[
\begin{array}{rc|rcc}
 n&d&j&R_{n,j}&R_{n,j+1}\\[2pt]\hline
 4&1&1&1.256243&1.516679\\
 9&2&3&1.379705&1.514906\\
 16&3&5&1.444322&1.546393\\
 17&3&5&1.430428&1.529618
\end{array}
\]
Here $I_3\subset(1.24015,1.25993)$ and
$I_5\subset(1.48818,1.51191)$. All displayed ratios in the table
are rounded to six decimal places. The comparisons can be checked by
rational bounds using $1.059463094359<p<1.059463094360$, obtained by
taking twelfth powers. Thus $R_{n,e}\in I_5$ is impossible. Finally
$R_{n,4}\to p^4$ and $R_{n,7}\to p^7$. The limiting fifth misses by
less than two cents, so the limiting third gives the asserted infimum.
\end{proof}

For $N=3$ we can also minimize the triad error under a bound on the
highest degree. The first half-liberated triple to beat the free
$(8,12,17)$ has degrees $(22,28,34)$ and error $3.35641$ cents.
As the degree bound runs from $17$ to $161$, the successive records
on the free sphere are attained at
\[
 (8+16k,\ 12+25k,\ 17+36k),\qquad 0\le k\le4 .
\]
For fixed outer degrees $i<l$ the fifth is fixed, so only the third
needs to be optimized. It suffices to test the allowed eigenvalues
$\lambda_j$, $i<j<l$, nearest to $(25/16)\lambda_i$ on each side,
including equality. For each interval, if $x$ is its squared ratio
divided by its squared target, its absolute error is
$600\log_2\max(x,1/x)$ cents. Thus all comparisons can be made exactly
before taking logarithms.

The program \texttt{coltrane.py} reproduces these records with
\texttt{--records 161}. Its \texttt{--check} option independently
recovers $Q_r'(1)$ from noncrossing-pairing moments for $2\le N\le6$
and $1\le r\le5$. The program \texttt{mozart.py} computes the radial
exponents and checks the heat mixture and the radial energy by quadrature.

For a single angular mode we can measure both the rate of decay into
the ball and the frequency of vibration on the sphere. Both are
determined by the same spherical eigenvalue.

\begin{cor}
Boundary exponents and wave frequencies satisfy
\[
 \alpha_k=\sqrt{(N-1)\omega_k^2+(N-2)^2/4}-(N-2)/2.
\]
They agree when $N=2$, while for fixed $N>2$,
\[
 \alpha_k=\sqrt{N-1}\,\omega_k-\frac{N-2}{2}+O_N(\omega_k^{-1})
\]
as $k\to\infty$.
\end{cor}
\begin{proof}
Substitute $\lambda_k=\omega_k^2$ in Lemma~\ref{radialroots}.
For $N=2$ the correction terms vanish. Otherwise expand the square
root at infinity, using $\omega_k\to\infty$.
\end{proof}

For the disk the attenuation exponent of a mode is exactly its wave
frequency. In higher dimensions their leading ratio is $\sqrt{N-1}$.
Both quantities come from the scalar Laplacian. A Dirac interpretation
of the boundary derivative would require additional first-order
structure.

Finally, the growth of the wave frequencies tells us how to choose
degrees for any chord with integer frequency ratios. On the free sphere
the pitch grows like the square root of the degree, while on the other
two spheres it grows linearly.

\begin{cor}\label{just}
Fix $N\ge3$ and positive integers $b_1,\ldots,b_s$. On the free sphere,
the modes $b_1^2m,\ldots,b_s^2m$, tuned to a common first note, converge
in frequency ratios to $b_1:\cdots:b_s$. On the classical and
half-liberated spheres, the modes $b_1m,\ldots,b_sm$ have the same
limit as $m\to\infty$.
\end{cor}
\begin{proof}
For the free sphere $\lambda_r=c_Nr+O_N(1)$, so the ratio of the
pitches in degrees $b^2m$ and $b_1^2m$ tends to $b/b_1$.
The classical formula gives $\lambda_r=r^2/(N-1)+O_N(r)$, and the
half-liberated formula gives $\lambda_r=r^2/(2(N-1))+O_N(r)$.
Taking square roots at degrees $bm$ and $b_1m$ gives the same limit.
\end{proof}

Thus degrees $16m,25m,36m$ on the free sphere, and $4m,5m,6m$ on the
other 2 spheres, approach $4:5:6$. The finite comparison is sharper:
the free major triad already starts in degree $8$ and beats the
quantum-integer benchmark of Proposition~\ref{triad}. Summarizing, in just intonation, our spheres sound better than Connes'.

\par\end{document}